\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Zero Distributions and a Quartic Oscillator at the Spectral Edge of a Third-Order Differential Operator}
\newcommand{\VersionDate}{29 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
For each integer \(D\ge1\) we study a third-order differential
operator on polynomials of degree at most \(D\). Within a five-parameter family, a sharp inequality
gives \(D+1\) positive simple eigenvalues with a prescribed zero pattern. In increasing order, starting at \(j=0\),
the \(j\)-th eigenpolynomial has \(j\) simple zeros in \((0,4)\) and
\(D-j\) in \((4,\infty)\). We prove this count by locating the zeros
on two scales and excluding collisions as the deformation decreases.

For \(m>-1\) and \(e\in\{0,1\}\) we allow either sign of \(t\) provided
\(t+e(12D+4m+10)+2(3D+m+1)>0\).
Suppose \(m/D\to\rho\) and \(t=o(D^2)\).
The eigenvalues
divided by \(D^3\) have a limiting distribution with lower edge
\(\rho^2(9-\rho)/27\) for \(0\le\rho\le6\) and \(4\) thereafter.
The upper edge is \(\rho^2+4\rho+8\). For \(j/D\to\theta\in[0,1]\)
the scaled eigenvalue tends to the corresponding quantile, with the
two edges at \(\theta=0,1\). For the same sequence \(j=j(D)\), the
normalized zero-counting measure of the \(j\)-th eigenpolynomial in
the coordinate \(y=X-4\) has an absolutely continuous weak limit.
We derive its density and support from a cubic equation whose parameter
is the spectral quantile.

At \(\rho=6\) the limiting spectral mass within distance \(\delta\)
of the lower edge is asymptotic to a constant times \(\delta^{3/4}\).
Now take \(t=0\), fix \(j,e\), and let
\(m=6D+\kappa_D D^{1/3}\), \(\kappa_D\to\kappa\).
After centering at \(4D^3-(6+12e)D^2\) and scaling by \(D^{5/3}\),
the eigenvalue tends to a level of a quartic oscillator.
The rescaled eigenpolynomial converges locally uniformly after
normalization, and we recover the individual zeros nearest \(4\).
The two values of \(e\) select the even and odd solutions.
\end{abstract}

\section{The spectral problem}\label{sec:intro}

A tridiagonal matrix with positive adjacent products can be made
symmetric. This explains why its eigenvalues are real. How can we
also locate the zeros of its eigenvectors when these are written as
polynomials? Our example arose from applying sums of transpositions
with a common index to two arguments of a permutation-invariant
trilinear form. The integer parameters
in that problem are a level \(2D+e\) with parity \(e\), and an ambient
size \(3(2D+e)+m\). We take the resulting polynomial operator as our
starting point and allow \(m\) to be real.

Fix an integer \(D\geq 1\), real parameters \(m,t\geq0\) and
\(e\in\{0,1\}\). Write \(y=X-4\). With primes denoting differentiation
in \(X\), set
\begin{equation}\label{eq:op}
  \mathcal P_t f=A f'''+B f''+C_t f'+D^3Xf ,
\end{equation}
where
\begin{align*}
 A&=-X^2(X-4)^2,\\
 B&=X(X-4)\bigl(3(D-1)X+4m+10\bigr),\\
 C_t&=(-3D^2+3D-1)X^2-4(m+1)(m+2)\\
 &\quad+\bigl(12D^2-6D+m^2+5m+8+e(12D+4m+10)+t\bigr)X .
\end{align*}

Here \(t\) adds the Euler operator \(tX\partial_X\). We let \(t\)
grow to separate the zeros and then follow them back to the desired
value. The parity parameter can be absorbed into the deformation,
\[
 \mathcal P_{m,t,e}=\mathcal P_{m,\delta,0},
 \qquad \delta=t+e(12D+4m+10).
\]
We retain \(e\) to distinguish the two original families at \(t=0\).
The double zeros of \(A\) lead to two tridiagonal matrices with
raising coefficient \((D-k)^3\). In powers of \(X-4\) the two
off-diagonal entries across each link have the same sign. In powers of
\(X\) they have opposite signs. Positive row weights make the
off-diagonal part skew-symmetric. The first basis orders the eigenvalues.
The second expresses each as a weighted average of the entries \(d_k\)
defined by
\begin{align*}
 \beta_k&=12D^2-12Dk+6D+m^2+4mk+m+8k^2-2k+2\\
        &\quad+e(12D+4m+10),\qquad d_k=k(\beta_k+t).
\end{align*}

\begin{theorem}\label{thm:finite}
The space \(\mathbb R[X]_{\le D}\) is invariant under \(\mathcal P_t\).
Its \(D+1\) eigenvalues satisfy
\[
  0<\lambda_0<\lambda_1<\cdots<\lambda_D<d_D .
\]
Each eigenvalue has a unique monic eigenpolynomial. It has degree \(D\)
and is nonzero at \(X=0\) and \(X=4\).
\end{theorem}

\begin{theorem}\label{thm:roots}
For every \(t\geq0\), the monic eigenpolynomial of \(\lambda_j\)
has \(j\) zeros in \(0<X<4\) and \(D-j\) in \(X>4\), all simple.
Equivalently, in the variable \(y=X-4\) the two intervals are
\((-4,0)\) and \((0,\infty)\).
\end{theorem}

Theorems~\ref{thm:finite} and~\ref{thm:roots} hold together in a larger
range. For every \(m>-1\) and arbitrary real \(e,t\), their exact joint
condition is
\begin{equation}\label{eq:sharp}
  T:=t+e(12D+4m+10)+2(3D+m+1)>0 .
\end{equation}
We prove this in Theorem~\ref{thm:sharp} as a special case of a
five-parameter family. The two sides of the threshold can already be
seen for \(D=1\). Here \(d_1=T+4+4ab\), with \(a=(m+1)/2\),
\(b=1+m/2\). The characteristic polynomial
\(q(\lambda)=\lambda^2-d_1\lambda+16ab\)
satisfies \(q(4)=-4T\). The polynomial \(X-r\) has eigenvalue
\(\mu\) if and only if \(q(\lambda)=(\lambda-\mu)(\lambda-r)\).
The two factors are counted with multiplicity.

\paragraph{How the count persists.}
For large \(t\), Theorem~\ref{thm:profiles} locates \(j\) zeros on
the scale \(1/t\) and \(D-j\) on the scale \(t\).
As \(t\) decreases the monic coefficients vary continuously
(Lemma~\ref{lem:branches}). A zero cannot reach \(0\) or \(4\)
by Theorem~\ref{thm:finite}. Two real zeros cannot merge while the
remaining factors are real and linear
(Theorem~\ref{thm:collision}). These facts preserve both counts in
Section~\ref{sec:continuation}.

\paragraph{Two limiting distributions.}
Each eigenvalue contributes weight \(1/(D+1)\) to the empirical
spectrum. At each degree choose one rank \(j=j(D)\). Each zero of
its eigenpolynomial contributes weight \(1/D\) to a second probability
measure. When \(t=o(D^2)\), \(m/D\to\rho\) and \(j/D\to\theta\),
the \(\theta\)-quantile of the first limiting law
selects the second (Theorem~\ref{thm:measure}). The masses \(\theta\)
and \(1-\theta\) in the two intervals will select the boundary values
that give the density in Theorem~\ref{thm:density}.

\paragraph{What happens to a fixed rank?}
At \(j/D\to0\) the limiting zero law has no mass to the left of \(4\).
Yet for fixed \(j\) the polynomial still has \(j\) zeros there.
Section~\ref{sec:critical} analyzes the change in the lower edge of the
limiting spectrum. Section~\ref{sec:quartic} returns to finite degree.
Fix \(j,e\), take \(t=0\) and set \(m=6D+\kappa_D D^{1/3}\) with
\(\kappa_D\to\kappa\). In \(z=D^{2/3}(4-X)/12\) the \(j\) missing
zeros converge to the positive zeros of a regular solution of a
second-order equation. The same quadratic
potential in \(z\) enters both descriptions of the transition.
In Section~\ref{sec:sector} the substitution \(z=q^2\) turns this
potential into a quartic one. The two choices of \(e\) select the even and odd solutions in \eqref{eq:oscillator}.

\paragraph{Related work.}
Mart\'inez-Finkelshtein and Saff~\cite{MFS} studied limiting Stieltjes
and Van Vleck polynomials with prescribed proportions of zeros in
bounded intervals. For second-order equations with three real
singularities and positive residues, Bourget and McMillen
\cite[Theorems~1 and~4(i), (20)--(23)]{BM} relate the spectral rank
to the count in two intervals and describe a critical proportion
where a gap closes. Their first rank is one. Here the order is three
and the second interval is unbounded.

Br\"and\'en~\cite[Theorem~1.3]{Branden} classifies zero patterns for
nondegenerate hyperbolicity preservers. For the full operator
\eqref{eq:op}, preservation fails for every \(D\ge1\).
For the zeroth and third derivatives the coefficient polynomials
have degrees \(r=1\) and \(r+3=4\), respectively. Their leading
coefficients \(D^3\) and \(-1\) violate the common-sign condition in
\cite[Proposition~2.4(2)]{Branden}. Section~\ref{sec:matrix}
gives an explicit counterexample. For \(D\ge3\), the comparison
interval in \cite[Theorem~1.3(3)]{Branden} would be \([0,4]\), the
convex hull of the zeros of \(A\). Theorem~\ref{thm:roots} places
\(D-j\) zeros of the \(j\)-th eigenpolynomial to the right of this interval.

Given the entry limits in Lemma~\ref{lem:scaling}, the weak spectral
limit and convergence of the extreme eigenvalues follow from Kuijlaars
and Van Assche~\cite[Theorems~1.4 and~1.10]{KVA}. Borcea and
Shapiro~\cite[proof of Theorem~1]{BS} used the same reduction for
the Lam\'e operator. The moment formula also follows from
Shapiro~\cite[Theorem~6]{Shapiro}. We explain both reductions in
Remark~\ref{rem:arrays}, give a direct proof, compute the two edges in
closed form and identify the
limit at every rank, including the transition at \(\rho=6\).

For a fixed higher Lam\'e operator, Holst and Shapiro
\cite[Theorem~3]{Holst} derive a zero law along subsequences with
convergent normalized Van Vleck polynomials. In our problem the
coefficients vary with \(D\), and all three derivative orders
survive in the limiting equation. This balance also occurs for the
homogenized spectral pencils of Borcea, B\o gvad and Shapiro
\cite{BBS}. Here the operator raises degrees below \(D\).
The spectral rank determines the constant in the cubic, and we must
also rule out loss of mass at infinity.

For a real even quartic potential with positive leading coefficient,
consider eigenfunctions that decay at both ends of the real line.
Eremenko, Gabrielov and Shapiro~\cite[Theorem~1]{EGS} proved that
all their nonreal zeros lie on the imaginary axis. Here this follows
from a limit of polynomials with real zeros in \(z=q^2\).
Shapiro and Tater~\cite[Section~3.3]{ST} describe a rescaling due
to Eremenko and Gabrielov~\cite[p.~22, (5)]{EG} from quasi-exactly
solvable sextic potentials to an even quartic potential.
We start from a finite third-order equation and track the ordered
eigenvalue, normalized solution and individual zeros together.

\section{Two polynomial bases}\label{sec:matrix}

\begin{lemma}\label{lem:columns}
Put
\begin{align*}
 u_k&=(D-k)^3, & l_k&=-4k(m+2k)(m+2k-1),\\
 b_k&=d_k+4(k+1)u_k-4ku_{k-1},&
 c_k&=8k(2k-1+2e)(3D+m+2+e-k)+4tk .
\end{align*}
At \(k=0\) read \(ku_{k-1}\) as zero. For \(0\leq k\leq D\), omitting
terms of degree \(-1\),
\begin{align}
 \mathcal P_t X^k&=u_kX^{k+1}+d_k X^k+l_k X^{k-1},\label{eq:X}\\
 \mathcal P_t y^k&=u_ky^{k+1}+b_k y^k+c_k y^{k-1}.\label{eq:y}
\end{align}
We have \(u_D=l_0=c_0=0\), \(u_k>0\) for \(k<D\), and
\(l_k<0<c_k\) for \(1\leq k\leq D\).
\end{lemma}

\begin{proof}
In either coordinate \(z=X\) or \(z=y\), the factors of \(A\) and \(B\)
give \(z^2\mid A\) and \(z\mid B\). The three derivatives of \(z^k\)
therefore contribute only to powers between \(k-1\) and \(k+1\).
The coefficient of \(z^{k+1}\) is
\[
 -k(k-1)(k-2)+3(D-1)k(k-1)+(-3D^2+3D-1)k+D^3=u_k .
\]
Collecting the next two powers in \(X\) gives \eqref{eq:X}. In the
shifted coordinate, comparison of the coefficient of \(X^k\) in
\(\mathcal P_t(X-4)^k\) gives \(b_k\). For the bottom coefficient
in \eqref{eq:y}, evaluate the three factors \(A/y^2,B/y,C_t\) at \(4\).
The result is
\[
 k\bigl(-16(k-1)(k-2)+(48D+16m-8)(k-1)+C_t(4)\bigr).
\]
This is \(c_k\) for either allowed value of \(e\). A derivative of
order greater than \(k\) contributes zero in all these calculations.
The identity
\(e^2=e\) is used in writing \(c_k\) in factored form.
The signs follow directly from the factors.
\end{proof}

Equivalently, put \(\vartheta=X\partial_X\), and let \(\beta(\vartheta)\)
denote the polynomial in \(\vartheta\) obtained from \(\beta_k\).
By \eqref{eq:X},
\[
 \mathcal P_t=X(D-\vartheta)^3+\vartheta(\beta(\vartheta)+t)
   -16X^{-1}\vartheta\bigl(\vartheta+m/2\bigr)
                         \bigl(\vartheta+(m-1)/2\bigr).
\]
The numerator in the last term is a multiple of \(X\) since
\(\vartheta g=Xg'\). Thus the formula acts on every polynomial,
including constants.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
The vanishing of \(u_D\) gives invariance. In the \(y\)-basis let
\(M\) denote the matrix whose \(k\)-th column is \eqref{eq:y}. Set
\(a_k=\sqrt{u_k c_{k+1}}\) for \(0\le k<D\).
Starting from \(w_0=1\), put \(w_{k+1}=w_k u_k/a_k\). Then
\(M W=W J\), with \(W=\operatorname{diag}(w_k)\) positive and
\(J\) symmetric tridiagonal with diagonal \(b_k\) and adjacent
entries \(a_k\). The spectral theorem gives a real eigenbasis for \(J\).
Its first row determines the second component of an eigenvector from
the first. Each successive row gives the next component since \(a_k>0\).
Thus each eigenspace has dimension one, and the eigenvalues are distinct.
The similarity transfers this statement to \(M\).

Any nonzero eigenpolynomial of degree \(k<D\) would have a nonzero term
of degree \(k+1\) after applying \(\mathcal P_t\). Consequently every
eigenpolynomial has degree \(D\), and normalization to a monic polynomial
is unique. By either column formula, if the lowest power present were
\(k>0\), the coefficient of power \(k-1\) in the image would be
nonzero. Thus the constant coefficient is nonzero in both bases.

For the eigenvalue bounds return to \eqref{eq:X}. Write
\(f=\sum_{k=0}^D v_k X^k\) and set
\[
 p_0=1,\qquad p_{k+1}=-p_k l_{k+1}/u_k>0 .
\]
Multiply row \(k\) of the eigenvalue equation by \(p_k v_k\) and sum.
The two contributions of \(v_kv_{k+1}\) cancel, giving
\begin{equation}\label{eq:energy}
   \lambda\sum_{k=0}^D p_k v_k^2=\sum_{k=0}^D p_k d_k v_k^2 .
\end{equation}
Now \(\beta_k>0\) since \(12D^2-12Dk\geq0\), \(6D-2k\geq0\) and
the remaining terms have positive sum. Moreover,
\begin{align*}
 d_D-d_k=(D-k)\bigl(&2+4D(D-k)+4D^2+8k^2+2(D-k)+2D\\
    &+e(12D+4m+10)+4m(D+k)+m^2+m+t\bigr).
\end{align*}
In \eqref{eq:energy}, \(v_0\ne0\) and \(v_D\ne0\). The former makes
the upper bound strict and the latter makes the lower bound strict.
\end{proof}

\begin{remark}[Failure of real-root preservation]\label{rem:preserver}
Theorem~\ref{thm:roots} concerns eigenpolynomials. Even within
the invariant space, real-rooted inputs can have images with no real
zeros. For \(D=2\) and \(m=e=t=0\), \eqref{eq:X} gives
\(\mathcal P_0[(X-12)^2]=60X^2+192\).

On the full polynomial ring, preservation fails for every \(D\ge1\).
Extend the formulas for
\(d_k,l_k\) to all \(k\ge1\). Set \(R=|d_{D+1}|+1\) and
\(p=X^{D-1}(X-R)(X+R)\). The calculation of \eqref{eq:X} gives the
three highest coefficients of \(\mathcal P_t p\), in descending order,
\[
 A_0=-1,\qquad A_1=d_{D+1},\qquad A_2=l_{D+1}-R^2 .
\]
These satisfy \(A_1^2-2A_0A_2<0\) since \(l_{D+1}<0\).
For a polynomial of degree at least two with only real roots \(u_i\)
counted with multiplicity, expanding \(A_0\prod_i(X-u_i)\) gives
\(A_1^2-2A_0A_2=A_0^2\sum_i u_i^2\).
Thus \(p\) has only real zeros and its image has a nonreal zero.
\end{remark}

\section{Interior collisions}\label{sec:collision}

\begin{lemma}[A local test]\label{lem:test}
Suppose \(Af^{(3)}+Bf''+Qf'+Vf=0\) with real polynomial coefficients and
\(f=(X-x)^2g\), where \(x\) is real and \(g(x)\ne0\).
If \(g\in\mathbb R[X]\) has degree \(n\) and only real roots, then at \(x\)
\[
 -(n+2)B^2-3nA'B+3nA(B'+Q)\ge0 .
\]
\end{lemma}

\begin{proof}
Evaluate the equation and its derivative at \(x\), obtaining
\begin{align}
 3Ag'+Bg&=0,\label{eq:jet1}\\
 6Ag''+3(A'+B)g'+(B'+Q)g&=0.\label{eq:jet2}
\end{align}
Write \(\mathcal D_n(g)=(n-1)(g')^2-ngg''\).
Laguerre's inequality gives \(\mathcal D_n(g)\ge0\)
\cite[(4)]{CC}. Indeed, write \(g=c\prod_i(X-u_i)\) with
\(c\ne0\), listing zeros with multiplicity. For \(v_i=1/(x-u_i)\),
logarithmic differentiation gives \(g'/g=\sum_i v_i\) and
\(g''/g=(\sum_i v_i)^2-\sum_i v_i^2\), independently of \(c\). Thus
\[
 \frac{\mathcal D_n(g)}{g^2}
   =n\sum_i v_i^2-\Bigl(\sum_i v_i\Bigr)^2
   =\sum_{i<j}(v_i-v_j)^2 .
\]
The last sum is empty for \(n=0,1\). Eliminating derivatives via
\eqref{eq:jet1} and~\eqref{eq:jet2} gives
\[
 18A^2\mathcal D_n(g)
 =\bigl(-(n+2)B^2-3nA'B+3nA(B'+Q)\bigr)g^2 .
\]
Division by \(g^2\) proves the claim.
\end{proof}

\begin{theorem}\label{thm:collision}
For the operator \eqref{eq:op}, let \(f\) be a monic eigenpolynomial. At a real point \(x\ne0,4\)
its multiplicity is at most two. If \(x>0\), \(x\ne4\), there is no
factorization \(f=(X-x)^2g\) with \(g(x)\ne0\) and \(g\) a product of
real monic linear factors, repetitions allowed.
\end{theorem}

\begin{proof}
If the multiplicity \(k\) is at least three, the coefficient of
\((X-x)^{k-3}\) in the equation comes solely from \(A f'''\).
It is nonzero since \(A(x)\ne0\). This also disposes of any higher
multiplicity when several roots coalesce.

A double zero forces \(D\ge2\). If \(D=2\), then \(g=1\) and
\eqref{eq:jet1} contradicts \(B(x)\ne0\).
For \(D\ge3\), apply Lemma~\ref{lem:test} with \(Q=C_t\) and \(n=D-2\).
Write its left-hand side as \(A R\), with \(A<0\) at \(x\).
The sign of \(R\) can be read without estimating \(g\).
With \(v=D-3\), expansion gives
\begin{align*}
 R={}&(15v+33)x^2+(4v+36)m^2+(92v+252)m+196v+396\\
 &+x\bigl(36v^3+294v^2+732v+594+(24v^2+111v+135)m\\
 &\hspace{2.1em}+3(v+1)m^2+e(36v^2+174v+138+12(v+1)m)+3(v+1)t\bigr).
\end{align*}
All terms are nonnegative and the constant term is positive, so \(R>0\).
Since \(A<0\), we have \(AR<0\), contradicting Lemma~\ref{lem:test}.
\end{proof}

\section{Two limits at large deformation}\label{sec:large}

For large \(t\) we seek small zeros in the coordinate \(z=tX\)
and large zeros in the reciprocal coordinate \(z=t/X\).
In the latter coordinate the factor \(z^D\) in \eqref{eq:profiles}
reverses the order of the coefficients. Both profiles come from powers
of linear factors by the coefficient maps \(T_a\) below. The next lemma also follows from
Katkova, Shapiro and Vishnyakova~\cite[Theorem~6 and Lemma~7(ii)]{KSV}.
For degree \(n\ge2\), take the Schur--Szeg\H{o} product of \(p(-X)\)
with \(n!L_n^{(a-1)}(-X)/(a)_n\).
The latter has coefficients \(\binom nk/(a)_k\) and simple negative
zeros since \(a-1>-1\) \cite[\S\S18.2, 18.3, 18.5.12]{DLMF}.
Multiplying ordinary coefficients of like degree and dividing by
\(\binom nk\) gives \((T_a p)(-X)\). The product has degree \(n\)
and splits over \(\mathbb R\). Its coefficients have one strict sign,
so its zeros are negative. The minimum ratio of consecutive moduli
in increasing order, counting multiplicities, is at least that of
the Laguerre factor. This bound is strictly greater than one even
when \(p\) has repeated roots. Degrees zero and
one are immediate. We now use Rolle's theorem to prove the
simplicity assertion needed for both profiles.

\begin{lemma}\label{lem:multiplier}
For \(a>0\) let \(T_a\) divide the coefficient of \(X^k\) by
\((a)_k=\prod_{i=0}^{k-1}(a+i)\). If a nonzero real polynomial \(p\)
splits over \(\mathbb R\) and all its zeros are positive, then \(T_a p\)
has the same degree and all its zeros are positive and simple.
Repeated zeros of \(p\) are allowed.
\end{lemma}

\begin{proof}
Induct on the degree, simultaneously for all \(a>0\). A nonzero constant
is unchanged. Write \(p=(X-b)g\) with \(b>0\), and put \(h=T_{a+1}g\).
By the induction hypothesis \(h\) has \(\deg g\) distinct positive zeros.
Comparison of coefficients gives
\[
 aT_a p=(X-ab)h-bXh'.
\]
On \(x>0\), the derivative of \(x^a\exp(-x/b)h(x)\) is
\(-a x^{a-1}\exp(-x/b)(T_a p)(x)/b\). The weighted function is zero at
\(0\), at the zeros of \(h\), and in the limit at infinity. Rolle's theorem
gives a derivative zero in each bounded gap. In the last gap, the square
of the function takes a positive value and tends to zero, so it attains
a positive maximum in the interior. This supplies one more derivative
zero, accounting for the full degree of \(T_a p\).
\end{proof}

\begin{theorem}\label{thm:profiles}
Fix \(D,m,e\) and let \(t_n>0\) tend to infinity. For each \(n\)
choose a nonzero eigenpolynomial \(f_n\) of \(\mathcal P_{t_n}\)
with eigenvalue \(\lambda_n\). Assume \(\lambda_n/t_n\to j\)
for some \(j\in\{0,\ldots,D\}\). Suppress \(n\) and write
\(f=\sum_{k=0}^D f_k X^k\). Put
\[
 P=T_{1+m/2}T_{(m+1)/2}(X-16)^j,\qquad
 Q=T_1T_1(X-1)^{D-j}.
\]
These polynomials have respectively \(j\) and \(D-j\) distinct positive
zeros. The following limits hold coefficientwise in \(z\), with the second
expression on the left interpreted as a polynomial.
\begin{equation}\label{eq:profiles}
 \frac{f(z/t)}{f_0}\longrightarrow \frac{P(z)}{P(0)},\qquad
 \frac{z^D f(t/z)}{t^D f_D}\longrightarrow \frac{Q(z)}{Q(0)}.
\end{equation}
\end{theorem}

Since \((-n)_k/k!=(-1)^k\binom nk\), with both sides zero
for \(k>n\), the two normalized profiles in terminating
hypergeometric notation are
\[
 {}_1F_2\bigl(-j\,;\,1+m/2,(m+1)/2\,;\,z/16\bigr),
 \qquad {}_1F_2\bigl(j-D\,;\,1,1\,;\,z\bigr).
\]

\begin{proof}
The zero assertions follow by two applications of
Lemma~\ref{lem:multiplier}. For each \(t>0\), all four denominators
in \eqref{eq:profiles} are nonzero by this lemma and Theorem~\ref{thm:finite}.
Write \(F_k=f_k\) or \(F_k=f_{D-k}\).
\begin{samepage}
For \(0\le k<D\), equation~\eqref{eq:X} gives
\[
 U_k F_{k+1}=(\lambda-r_k\beta_{r_k}-r_kt)F_k-V_k F_{k-1}.
\]
Here \(V_0=0\) and the last term is omitted at \(k=0\). The two choices are as follows.
\[
 \begin{array}{c|ccc}
 F_k & U_k & r_k & V_k\ (k>0)\\ \hline
 f_k & l_{k+1} & k & u_{k-1}\\
 f_{D-k} & (k+1)^3 & D-k & l_{D-k+1}
 \end{array}
\]
\end{samepage}%
Setting \(w_k=F_k/(F_0t^k)\) gives \(w_0=1\) and
\[
 U_k w_{k+1}=(\lambda/t-r_k\beta_{r_k}/t-r_k)w_k
             -V_k w_{k-1}/t^2 .
\]
Since \(U_k\ne0\), induction gives limits \(v_k\) with
\(v_0=1\) and \(U_k v_{k+1}=(j-r_k)v_k\).
For \(T_aT_b(X-c)^n\) the coefficient \(p_k\) is
\(\binom nk(-c)^{n-k}/((a)_k(b)_k)\) for \(0\le k\le n\), and zero thereafter.
Thus for every \(k\ge0\),
\[
  c(k+1)(a+k)(b+k)p_{k+1}=(k-n)p_k .
\]
For \(P\) the factor on the left is
\(16(k+1)(1+m/2+k)((m+1)/2+k)=-l_{k+1}\), and \(k-n=k-j\).
For \(Q\) the factor is \((k+1)^3\), and \(k-n=j-(D-k)\).
After division by \(p_0\) these are exactly the two recurrences for
\(v_k\), including the step at \(k=n\) when \(n<D\).
\end{proof}

\section{From the two scales to an exact count}\label{sec:continuation}

\begin{lemma}\label{lem:branches}
The ordered eigenvalues \(\lambda_j(t)\) and the coefficients of the
associated monic polynomials \(f^{(j)}_t\) are continuous on
\([0,\infty)\). Moreover,
\[
  \lim_{t\to\infty}\frac{\lambda_j(t)}{t}=j .
\]
\end{lemma}

\begin{proof}
Write \(M(t)\) for the matrix in the \(y\)-basis. By \eqref{eq:y},
\(M(t)=M(0)+tS\), where \(S\) is upper triangular with diagonal
\(0,1,\ldots,D\) and entries \(4k\) in positions \((k-1,k)\).
At each finite \(t\) the characteristic polynomial of \(M(t)\)
has \(D+1\) distinct real zeros. The same holds for the characteristic
polynomial of \(S\), the limit of \(M(t)/t\) as \(t\to\infty\).
In either case, the determinants defining the characteristic polynomials
converge pointwise as the matrix approaches its limit. Take disjoint
closed intervals of arbitrarily small radius centered on the limiting
zeros. At the two ends of each interval the limiting polynomial has
opposite signs, and these signs persist for all sufficiently close
matrices. Each interval therefore contains a zero. Counting the degree
shows that there is exactly one per interval, in increasing order.

For the eigenpolynomial, take the first recurrence in the proof of
Theorem~\ref{thm:profiles} and divide by \(f_0\). Starting at \(1\), it
determines each \(f_k/f_0\) continuously in \(t\). The last ratio
\(f_D/f_0\) never vanishes. Division by it gives the monic coefficients.
\end{proof}

Lemma~\ref{lem:branches} identifies the rank in the two limits
and gives continuity along that branch. The proof combines these
inputs with the exclusions in Sections~\ref{sec:matrix} and~\ref{sec:collision}.
At a first collision, all the remaining roots are still real.
\begin{center}
\begin{tikzpicture}[font=\footnotesize,box/.style={draw=ink!80,fill=ink!4,
  align=center,inner sep=4pt,minimum height=10mm}]
\node[box] (start) at (-4.8,0) {Two scales \(t^{-1},t\) at rank \(j\)\\Theorem~\ref{thm:profiles}, Lemma~\ref{lem:branches}};
\node[box] (move) at (0,0) {Continuous coefficients\\Lemma~\ref{lem:branches}};
\node[box] (wall) at (4.8,0) {No endpoint zeros or\\real-root collisions\\Theorems~\ref{thm:finite} and~\ref{thm:collision}};
\node[box] (end) at (0,-1.60) {Counts \(j,D-j\) for all \(t\ge0\)\\Theorem~\ref{thm:roots}};
\draw[->,ink] (start.south)|-(end.west);
\draw[->,ink] (move.south)--(end.north);
\draw[->,ink] (wall.south)|-(end.east);
\end{tikzpicture}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:roots}]
Fix \(j\). By Lemma~\ref{lem:branches} we can apply
Theorem~\ref{thm:profiles} to the \(j\)-th branch. Surround each zero of
\(P\) by a small closed interval in \((0,\infty)\), with the intervals
pairwise disjoint. In the first limit of \eqref{eq:profiles} the opposite
signs at the endpoints persist. The resulting \(j\) zeros in the
\(z\)-variable give \(j\) distinct zeros \(X=z/t\) in \((0,4)\) for large
\(t\). Repeating the argument for \(Q\) gives \(D-j\) zeros \(X=t/z\)
in \((4,\infty)\). An empty collection of intervals handles either
constant profile. This accounts for all \(D\) zeros.

Let \(E\subseteq[0,\infty)\) be the set of \(t\) with these distinct
zeros in the two prescribed intervals. The same argument with sign
changes and coefficient continuity makes \(E\) relatively open.
For closedness let \(t_n\in E\) tend to \(t\), and write
\(f_n=f_{t_n}^{(j)}\). For every zero \(r\) of \(f_n\),
\[
 1+r\leq \prod_{f_n(u)=0}(1+u)=|f_n(-1)|.
\]
The right side stays bounded. After taking a subsequence, the full
vector of zeros converges, with the first \(j\) entries in \([0,4]\)
and the others in \([4,\infty)\). The product of the corresponding
monic linear factors is \(f_t^{(j)}\) by continuity. Neither endpoint
can occur by Theorem~\ref{thm:finite}. A repeated entry would give
a multiple zero with all remaining factors real, excluded by
Theorem~\ref{thm:collision}. Hence \(t\in E\). Connectedness now gives
\(E=[0,\infty)\), and translation by four gives the stated count in \(y\).
\end{proof}

\section{The sharp deformation range}\label{sec:sharp}

We allow independent shifts in the three factors controlling the
upward and downward transitions. Let \(a,b,c,d>0\) and \(T\in\mathbb R\).
Set
\begin{align*}
 p&=X(X-4), & F&=(3D-5+c+d)X+4(1+a+b),\\
 U(k)&=(D-k)(D-k-1+c)(D-k-1+d),\\
 Q&=(U(1)-U(0))p+(T+4ab)X-16ab .
\end{align*}
Consider the operator
\[
 \mathcal L_T f=-p^2 f^{(3)}+pF f''+Q f'+U(0)Xf .
\]

\begin{theorem}\label{thm:sharp}
For \(D\ge1\) the space of polynomials of degree at most \(D\) is
invariant under \(\mathcal L_T\). Its restriction has \(D+1\)
distinct real eigenvalues with the ordered simple zero counts of
Theorem~\ref{thm:roots} if and only if \(T>0\). In that case each
eigenvalue \(\lambda\) has a unique monic eigenpolynomial of degree
\(D\). Its zeros \(r_i\) satisfy, with \(d_D^*=[X^D]\mathcal L_T X^D\),
\begin{equation}\label{eq:sums}
 \lambda=16ab\sum_{i=1}^D\frac1{r_i},\qquad
 d_D^*-\lambda=cd\sum_{i=1}^D r_i .
\end{equation}
In particular \(0<\lambda<d_D^*\).
\end{theorem}

\begin{proof}
Both expansions in Lemma~\ref{lem:columns} remain tridiagonal.
The coefficient of degree \(k+1\) is now
\[
 -k(k-1)(k-2)+(3D-5+c+d)k(k-1)+(U(1)-U(0))k+U(0)=U(k).
\]
In particular \(U(D)=0\). At the other end of each column the
coefficients in powers of \(X\) and \(X-4\) are, respectively,
\begin{align*}
 l_k^*&=-16k(k-1+a)(k-1+b),\\
 c_k^*&=4k\bigl(T+4(k-1)(3D+c+d-2+a+b-k)\bigr).
\end{align*}
For \(T>0\) these have opposite signs for \(1\le k\le D\),
since the last parenthesis is at least \(2(D-1)+a+b+c+d\).
Also \(U(k)>0\) for \(0\le k<D\). The proof in
Section~\ref{sec:matrix} now gives real simple eigenvalues, degree \(D\),
uniqueness, and nonvanishing at both endpoints.

A double zero forces \(D\ge2\). With \(A=-p^2,\ B=pF\) and \(n=D-2\),
the left-hand side in Lemma~\ref{lem:test} is
\[
 A R,\qquad R=DF^2+3n(pF'-p'F+Q).
\]
Put \(S=a+b\), \(V=c+d\) and
\(W(v,w)=n(v^2-vw+w^2+5v+5w+4)+2(1+v+w)^2\).
Expansion yields
\begin{align*}
 R(X)&=16W(a,b)+R_1X+W(c,d)X^2,\\
 R_1&=36n^3+[84+24(S+V)]n^2+16(1+S)(1+V)\\
    &\quad+n[3T+12(ab+cd)+8SV+32(S+V)+56].
\end{align*}
All coefficients are positive, including at \(n=0\). At \(x>0\),
\(x\ne4\), this contradicts \(A R\ge0\). Higher multiplicities
are excluded by the leading derivative as before.

To start the continuation, fix \(T>0\) and add \(sX\partial_X\)
with \(s\ge0\). The slope matrix in powers of \(X-4\) is unchanged.
Lemma~\ref{lem:branches} therefore gives \(\lambda_j(T+s)/s\to j\).
In the two recurrences of Theorem~\ref{thm:profiles} use the fixed
diagonal of \(\mathcal L_T\) in place of \(r_k\beta_{r_k}\).
The divisors are now \(l^*_{k+1}\) and
\(U(D-k-1)=(k+1)(k+c)(k+d)\). The preceding coefficient still has
a factor \(s^{-2}\) after normalization. Consequently the two profiles
before division by their constant terms are
\[
 T_a T_b(X-16)^j,\qquad T_c T_d(X-1)^{D-j}.
\]
Lemma~\ref{lem:multiplier} supplies all the required positive simple
zeros. Successive coefficient ratios to the constant coefficient
depend continuously on \(s\) by the first recurrence. The argument
of Section~\ref{sec:continuation} applies down to \(s=0\), using the
collision test just proved.

At \(X=0\), logarithmic differentiation gives the first formula
in \eqref{eq:sums}. Comparing coefficients of \(X^D\) gives the
second since \(U(D-1)=cd\) and \([X^{D-1}]f=-\sum_i r_i\).
Conversely, if all the stated counts hold in increasing order, then
evaluation at \(4\) gives
\[
 \lambda_j-4U(0)=4T\sum_i(4-r_i)^{-1}.
\]
The sum is negative for \(j=0\) and positive for \(j=D\).
If \(T\le0\) this forces \(\lambda_0\ge\lambda_D\), a contradiction.
\end{proof}

For \(a=(m+1)/2,\ b=1+m/2,\ c=d=1\), direct substitution of
\eqref{eq:sharp} gives \(\mathcal L_T=\mathcal P_t\) and \(d_D^*=d_D\).
This proves the exact joint range claimed after Theorem~\ref{thm:roots}.
One useful parametrization takes \(e=\alpha-1/2,\ t=4e(e-1)\)
for \(\alpha>0\), giving \(T=4\alpha(3D+m+\alpha+1/2)>0\).

\section{Scaling and the two band edges}\label{sec:bands}

In the next sections \(D\to\infty\), \(m>-1\), \(e\in\{0,1\}\)
and \(t\) satisfies \eqref{eq:sharp}. We allow signed deformations
with \(t/D^2\to0\), including \(t=0\). When \(m/D\to\rho\), the limit
\(\rho\) is nonnegative. The distributional and quantile limits in
Sections~\ref{sec:bands}--\ref{sec:critical} also hold for real \(e,t\)
satisfying \eqref{eq:sharp} with \(\delta=t+e(12D+4m+10)=o(D^2)\).
Indeed, replacing \((e,t)\) by \((0,\delta)\) leaves the operator unchanged.
For \(e=0,1\) the formulas of Lemma~\ref{lem:columns} still apply.
The signs of the off-diagonal entries in these two bases follow from
the proof of Theorem~\ref{thm:sharp}. For general real \(e\) the
coefficient \(c_k\) in that lemma requires the correction
\(-16ke(e-1)\).

For \(k/D\to s\), the two scaled
off-diagonal entries have the same limit \(a(\rho,s)\), counting a
missing entry as zero. The row estimate \eqref{eq:row} will therefore
give an interval of radius \(2a(\rho,s)\) about the limiting diagonal
entry \(b(\rho,s)\). The two functions are
\begin{align*}
 b(r,s)&=4+(r^2-12)s+(24+4r)s^2-8s^3,\\
 a(r,s)&=\sqrt{16s^2(1-s)^3(3+r-s)}.
\end{align*}

For fixed \(\rho\), call the region
\[
 0\le s\le1,\qquad b(\rho,s)-2a(\rho,s)\le x\le b(\rho,s)+2a(\rho,s)
\]
the band. Its horizontal coordinate is a matrix site.

\begin{lemma}\label{lem:scaling}
As \(D\to\infty\), let \(m/D\to\rho\geq0\) and \(k/D\to s\in[0,1]\)
with \(0\leq k\leq D\). The parameter \(e\) may vary in \(\{0,1\}\).
Assume \(m>-1\), \eqref{eq:sharp} and \(t=o(D^2)\).
Then the diagonal entry \(b_k/D^3\) and the adjacent entry
\(\sqrt{u_{k-1} c_k}/D^3\) tend respectively to \(b(\rho,s)\)
and \(a(\rho,s)\), taking the adjacent entry to be zero at \(k=0\).
\end{lemma}

\begin{proof}
Set \(r=m/D\), \(z=k/D\), \(h=1/D\), \(\eta=e/D\) and \(\xi=t/D^2\).
The exact scaled entries satisfy
\begin{align*}
 b_k/D^3&=b(r,z)+z\big(4\eta r+12\eta+
 h(r+10z-6)+h(10\eta-2h)+\xi\big),\\
 u_{k-1}c_k/D^6&=\big(8z(2z-h+2\eta)(3+r+2h+\eta-z)+4z\xi\big)(1-z+h)^3 .
\end{align*}
Since \(h,\eta,\xi\) tend to zero, taking the nonnegative square
root in the second formula proves the assertion.
\end{proof}

\begin{theorem}\label{thm:bands}
For every \(r\geq0\), the upper and lower band extrema on \(0\le s\le1\)
are
\begin{align*}
 \max_s \bigl(b(r,s)+2a(r,s)\bigr)&=r^2+4r+8,\\
 \min_s \bigl(b(r,s)-2a(r,s)\bigr)&=
       \begin{cases}r^2(9-r)/27&0\le r\le6,\\4&r\ge6.\end{cases}
\end{align*}
The upper value is attained at \(1\). The lower value is attained at
\(s_*=(6-r)(r+3)/(15r+54)\) for \(r\le6\) and at \(s_*=0\) for \(r\ge6\).
\end{theorem}

\begin{proof}
Write \(b=b(r,s)\), \(a=a(r,s)\), \(w=r^2+4r+8\) and \(v=r^2(9-r)/27\).
Expansion yields three factorizations,
\begin{align*}
 (b-w)^2-4a^2&=(r+2)^2(1-s)^2\big((r+2)^2+(8r+32)s\big),\\
 (b-4)^2-4a^2&=s^2(r+2)^3(r+8s-6),\\
 729\big((b-v)^2-4a^2\big)&=\big((r-6)^2+24rs\big)
       \big(r^2-3r-18+(15r+54)s\big)^2.
\end{align*}
First \(w-b=(1-s)((r+2)^2+s(4r+16-8s))\ge0\), so the first identity
gives \(b+2a\le w\), with equality at \(s=1\). For \(r\ge6\),
\(b-4=s(r^2-12+s(24+4r-8s))\ge0\). The second identity gives
\(b-2a\ge4\), with equality at \(s=0\).

For \(r<6\) we have \(4-v=(r-6)^2(r+3)/27>0\). Thus \(b-v\)
is positive at \(s=0\), and cannot vanish on \(0<s<1\) by the last
identity and \(a>0\). At \(s=1\), \(b=w>4\). It follows that
\(b-2a\ge v\). The squared linear factor vanishes at \(s_*\), which
lies in \((0,1)\) since \(15r+54-(6-r)(r+3)=r^2+12r+36>0\).
At \(r=6\) that site is \(0\).
\end{proof}

The upper bound in Theorem~\ref{thm:finite} has exactly this leading
term. At the finite ratio \(r=m/D\),
\[
 \frac{d_D}{D^3}=r^2+4r+8+
 \frac{4+r+e(12+4r)}D+\frac{2+10e+t}{D^2}.
\]
Thus even before passing to the limit we have an explicit upper
bound on every scaled eigenvalue.

Figure~\ref{fig:bands} shows how the minimizing site moves to \(s=0\)
when \(\rho\) reaches \(6\). At a given height, compare the band
with the fraction of scaled eigenvalues below that height.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.96cm,y=1cm,font=\small]
\begin{scope}[shift={(0,0)}]
\draw[black!40] (0,0) -- (5.6,0) (0,3.4) -- (5.6,3.4);
\draw[black!55] (4.45,0) -- (4.45,3.4) (0,0) -- (0,3.4);
\path[fill=ink!18] plot coordinates {
(0.0000,1.7000) (0.0667,1.7133) (0.1333,1.7267) (0.2000,1.7404) (0.2667,1.7544)
(0.3333,1.7685) (0.4000,1.7830) (0.4667,1.7976) (0.5333,1.8126) (0.6000,1.8277)
(0.6667,1.8432) (0.7333,1.8590) (0.8000,1.8750) (0.8667,1.8913) (0.9333,1.9080)
(1.0000,1.9249) (1.0667,1.9422) (1.1333,1.9598) (1.2000,1.9778) (1.2667,1.9961)
(1.3333,2.0148) (1.4000,2.0339) (1.4667,2.0534) (1.5333,2.0733) (1.6000,2.0936)
(1.6667,2.1143) (1.7333,2.1356) (1.8000,2.1572) (1.8667,2.1794) (1.9333,2.2021)
(2.0000,2.2253) (2.0667,2.2491) (2.1333,2.2735) (2.2000,2.2984) (2.2667,2.3240)
(2.3333,2.3502) (2.4000,2.3771) (2.4667,2.4047) (2.5333,2.4331) (2.6000,2.4623)
(2.6667,2.4923) (2.7333,2.5231) (2.8000,2.5549) (2.8667,2.5876) (2.9333,2.6214)
(3.0000,2.6562) (3.0667,2.6923) (3.1333,2.7295) (3.2000,2.7680) (3.2667,2.8080)
(3.3333,2.8495) (3.4000,2.8927) (3.4667,2.9376) (3.5333,2.9845) (3.6000,3.0336)
(3.6667,3.0852) (3.7333,3.1395) (3.8000,3.1971) (3.8667,3.2586) (3.9333,3.3252)
(4.0000,3.4000) (4.0000,3.4000) (3.9333,3.3048) (3.8667,3.2016) (3.8000,3.0937)
(3.7333,2.9825) (3.6667,2.8687) (3.6000,2.7532) (3.5333,2.6363) (3.4667,2.5185)
(3.4000,2.4003) (3.3333,2.2820) (3.2667,2.1639) (3.2000,2.0464) (3.1333,1.9297)
(3.0667,1.8141) (3.0000,1.7000) (2.9333,1.5875) (2.8667,1.4770) (2.8000,1.3687)
(2.7333,1.2628) (2.6667,1.1596) (2.6000,1.0593) (2.5333,0.9621) (2.4667,0.8683)
(2.4000,0.7781) (2.3333,0.6917) (2.2667,0.6093) (2.2000,0.5313) (2.1333,0.4576)
(2.0667,0.3887) (2.0000,0.3247) (1.9333,0.2658) (1.8667,0.2122) (1.8000,0.1641)
(1.7333,0.1218) (1.6667,0.0854) (1.6000,0.0552) (1.5333,0.0314) (1.4667,0.0141)
(1.4000,0.0036) (1.3333,0.0000) (1.2667,0.0036) (1.2000,0.0146) (1.1333,0.0332)
(1.0667,0.0595) (1.0000,0.0938) (0.9333,0.1363) (0.8667,0.1872) (0.8000,0.2466)
(0.7333,0.3148) (0.6667,0.3920) (0.6000,0.4783) (0.5333,0.5740) (0.4667,0.6792)
(0.4000,0.7942) (0.3333,0.9192) (0.2667,1.0543) (0.2000,1.1997) (0.1333,1.3557)
(0.0667,1.5224) (0.0000,1.7000)
} -- cycle;
\draw[ink,thick] plot coordinates {
(0.0000,1.7000) (0.0667,1.7133) (0.1333,1.7267) (0.2000,1.7404) (0.2667,1.7544)
(0.3333,1.7685) (0.4000,1.7830) (0.4667,1.7976) (0.5333,1.8126) (0.6000,1.8277)
(0.6667,1.8432) (0.7333,1.8590) (0.8000,1.8750) (0.8667,1.8913) (0.9333,1.9080)
(1.0000,1.9249) (1.0667,1.9422) (1.1333,1.9598) (1.2000,1.9778) (1.2667,1.9961)
(1.3333,2.0148) (1.4000,2.0339) (1.4667,2.0534) (1.5333,2.0733) (1.6000,2.0936)
(1.6667,2.1143) (1.7333,2.1356) (1.8000,2.1572) (1.8667,2.1794) (1.9333,2.2021)
(2.0000,2.2253) (2.0667,2.2491) (2.1333,2.2735) (2.2000,2.2984) (2.2667,2.3240)
(2.3333,2.3502) (2.4000,2.3771) (2.4667,2.4047) (2.5333,2.4331) (2.6000,2.4623)
(2.6667,2.4923) (2.7333,2.5231) (2.8000,2.5549) (2.8667,2.5876) (2.9333,2.6214)
(3.0000,2.6562) (3.0667,2.6923) (3.1333,2.7295) (3.2000,2.7680) (3.2667,2.8080)
(3.3333,2.8495) (3.4000,2.8927) (3.4667,2.9376) (3.5333,2.9845) (3.6000,3.0336)
(3.6667,3.0852) (3.7333,3.1395) (3.8000,3.1971) (3.8667,3.2586) (3.9333,3.3252)
(4.0000,3.4000)
};
\draw[ink,thick,dashed] plot coordinates {
(0.0000,1.7000) (0.0667,1.5224) (0.1333,1.3557) (0.2000,1.1997) (0.2667,1.0543)
(0.3333,0.9192) (0.4000,0.7942) (0.4667,0.6792) (0.5333,0.5740) (0.6000,0.4783)
(0.6667,0.3920) (0.7333,0.3148) (0.8000,0.2466) (0.8667,0.1872) (0.9333,0.1363)
(1.0000,0.0938) (1.0667,0.0595) (1.1333,0.0332) (1.2000,0.0146) (1.2667,0.0036)
(1.3333,0.0000) (1.4000,0.0036) (1.4667,0.0141) (1.5333,0.0314) (1.6000,0.0552)
(1.6667,0.0854) (1.7333,0.1218) (1.8000,0.1641) (1.8667,0.2122) (1.9333,0.2658)
(2.0000,0.3247) (2.0667,0.3887) (2.1333,0.4576) (2.2000,0.5313) (2.2667,0.6093)
(2.3333,0.6917) (2.4000,0.7781) (2.4667,0.8683) (2.5333,0.9621) (2.6000,1.0593)
(2.6667,1.1596) (2.7333,1.2628) (2.8000,1.3687) (2.8667,1.4770) (2.9333,1.5875)
(3.0000,1.7000) (3.0667,1.8141) (3.1333,1.9297) (3.2000,2.0464) (3.2667,2.1639)
(3.3333,2.2820) (3.4000,2.4003) (3.4667,2.5185) (3.5333,2.6363) (3.6000,2.7532)
(3.6667,2.8687) (3.7333,2.9825) (3.8000,3.0937) (3.8667,3.2016) (3.9333,3.3048)
(4.0000,3.4000)
};
\draw[black,thin] plot coordinates {
(4.4500,0.0001) (4.4677,0.0001) (4.4677,0.0798) (4.4854,0.0798) (4.4854,0.1579)
(4.5031,0.1579) (4.5031,0.2343) (4.5208,0.2343) (4.5208,0.3091) (4.5385,0.3091)
(4.5385,0.3823) (4.5562,0.3823) (4.5562,0.4538) (4.5738,0.4538) (4.5738,0.5237)
(4.5915,0.5237) (4.5915,0.5919) (4.6092,0.5919) (4.6092,0.6586) (4.6269,0.6586)
(4.6269,0.7236) (4.6446,0.7236) (4.6446,0.7870) (4.6623,0.7870) (4.6623,0.8488)
(4.6800,0.8488) (4.6800,0.9090) (4.6977,0.9090) (4.6977,0.9676) (4.7154,0.9676)
(4.7154,1.0246) (4.7331,1.0246) (4.7331,1.0800) (4.7508,1.0800) (4.7508,1.1338)
(4.7685,1.1338) (4.7685,1.1859) (4.7862,1.1859) (4.7862,1.2364) (4.8038,1.2364)
(4.8038,1.2853) (4.8215,1.2853) (4.8215,1.3325) (4.8392,1.3325) (4.8392,1.3780)
(4.8569,1.3780) (4.8569,1.4218) (4.8746,1.4218) (4.8746,1.4638) (4.8923,1.4638)
(4.8923,1.5040) (4.9100,1.5040) (4.9100,1.5424) (4.9277,1.5424) (4.9277,1.5787)
(4.9454,1.5787) (4.9454,1.6129) (4.9631,1.6129) (4.9631,1.6449) (4.9808,1.6449)
(4.9808,1.6741) (4.9985,1.6741) (4.9985,1.6998) (5.0162,1.6998) (5.0162,1.7188)
(5.0338,1.7188) (5.0338,1.7366) (5.0515,1.7366) (5.0515,1.7614) (5.0692,1.7614)
(5.0692,1.7902) (5.0869,1.7902) (5.0869,1.8217) (5.1046,1.8217) (5.1046,1.8556)
(5.1223,1.8556) (5.1223,1.8916) (5.1400,1.8916) (5.1400,1.9296) (5.1577,1.9296)
(5.1577,1.9695) (5.1754,1.9695) (5.1754,2.0112) (5.1931,2.0112) (5.1931,2.0547)
(5.2108,2.0547) (5.2108,2.0999) (5.2285,2.0999) (5.2285,2.1468) (5.2462,2.1468)
(5.2462,2.1954) (5.2638,2.1954) (5.2638,2.2457) (5.2815,2.2457) (5.2815,2.2975)
(5.2992,2.2975) (5.2992,2.3510) (5.3169,2.3510) (5.3169,2.4061) (5.3346,2.4061)
(5.3346,2.4629) (5.3523,2.4629) (5.3523,2.5212) (5.3700,2.5212) (5.3700,2.5811)
(5.3877,2.5811) (5.3877,2.6427) (5.4054,2.6427) (5.4054,2.7058) (5.4231,2.7058)
(5.4231,2.7706) (5.4408,2.7706) (5.4408,2.8370) (5.4585,2.8370) (5.4585,2.9049)
(5.4762,2.9049) (5.4762,2.9746) (5.4938,2.9746) (5.4938,3.0458) (5.5115,3.0458)
(5.5115,3.1187) (5.5292,3.1187) (5.5292,3.1932) (5.5469,3.1932) (5.5469,3.2693)
(5.5646,3.2693) (5.5646,3.3472) (5.5823,3.3472) (5.5823,3.4266) (5.6000,3.4266)
};
\fill (1.33333,0) circle (2.1pt);
\node[left,font=\footnotesize] at (0,3.4) {$H_\rho=8$};
\node[rotate=90] at (-.48,1.7) {$\lambda/D^3$};
\node[left,font=\footnotesize] at (0,0) {$L_\rho=0$};
\node[above] at (2,3.5) {$\rho=0$};
\node[below] at (2,-.02) {$s$};
\node[below,font=\footnotesize] at (4.45,-.14) {$0$};
\node[below,font=\footnotesize] at (5.025,-.14) {$F_D^{\mathrm{spec}}$};
\node[below,font=\footnotesize] at (5.60,-.14) {$1$};
\node[below] at (0,-.02) {$0$};
\node[below] at (4,-.02) {$1$};
\end{scope}
\begin{scope}[shift={(7.95,0)}]
\draw[black!40] (0,0) -- (5.6,0) (0,3.4) -- (5.6,3.4);
\draw[black!55] (4.45,0) -- (4.45,3.4) (0,0) -- (0,3.4);
\path[fill=ink!18] plot coordinates {
(0.0000,0.2519) (0.0667,0.2869) (0.1333,0.3222) (0.2000,0.3579) (0.2667,0.3940)
(0.3333,0.4305) (0.4000,0.4673) (0.4667,0.5046) (0.5333,0.5422) (0.6000,0.5802)
(0.6667,0.6186) (0.7333,0.6575) (0.8000,0.6968) (0.8667,0.7365) (0.9333,0.7766)
(1.0000,0.8173) (1.0667,0.8583) (1.1333,0.8999) (1.2000,0.9419) (1.2667,0.9844)
(1.3333,1.0274) (1.4000,1.0710) (1.4667,1.1150) (1.5333,1.1596) (1.6000,1.2048)
(1.6667,1.2505) (1.7333,1.2968) (1.8000,1.3437) (1.8667,1.3912) (1.9333,1.4393)
(2.0000,1.4880) (2.0667,1.5374) (2.1333,1.5875) (2.2000,1.6383) (2.2667,1.6897)
(2.3333,1.7420) (2.4000,1.7949) (2.4667,1.8487) (2.5333,1.9032) (2.6000,1.9586)
(2.6667,2.0148) (2.7333,2.0719) (2.8000,2.1300) (2.8667,2.1889) (2.9333,2.2489)
(3.0000,2.3099) (3.0667,2.3720) (3.1333,2.4352) (3.2000,2.4995) (3.2667,2.5651)
(3.3333,2.6320) (3.4000,2.7003) (3.4667,2.7700) (3.5333,2.8413) (3.6000,2.9142)
(3.6667,2.9889) (3.7333,3.0657) (3.8000,3.1446) (3.8667,3.2261) (3.9333,3.3108)
(4.0000,3.4000) (4.0000,3.4000) (3.9333,3.3012) (3.8667,3.1995) (3.8000,3.0965)
(3.7333,2.9928) (3.6667,2.8888) (3.6000,2.7847) (3.5333,2.6808) (3.4667,2.5774)
(3.4000,2.4745) (3.3333,2.3724) (3.2667,2.2711) (3.2000,2.1708) (3.1333,2.0716)
(3.0667,1.9737) (3.0000,1.8771) (2.9333,1.7820) (2.8667,1.6884) (2.8000,1.5964)
(2.7333,1.5062) (2.6667,1.4178) (2.6000,1.3314) (2.5333,1.2469) (2.4667,1.1645)
(2.4000,1.0842) (2.3333,1.0063) (2.2667,0.9306) (2.2000,0.8573) (2.1333,0.7865)
(2.0667,0.7183) (2.0000,0.6527) (1.9333,0.5898) (1.8667,0.5297) (1.8000,0.4724)
(1.7333,0.4181) (1.6667,0.3667) (1.6000,0.3184) (1.5333,0.2732) (1.4667,0.2313)
(1.4000,0.1926) (1.3333,0.1572) (1.2667,0.1252) (1.2000,0.0967) (1.1333,0.0718)
(1.0667,0.0504) (1.0000,0.0327) (0.9333,0.0188) (0.8667,0.0086) (0.8000,0.0024)
(0.7333,0.0000) (0.6667,0.0017) (0.6000,0.0074) (0.5333,0.0172) (0.4667,0.0312)
(0.4000,0.0495) (0.3333,0.0721) (0.2667,0.0990) (0.2000,0.1304) (0.1333,0.1663)
(0.0667,0.2068) (0.0000,0.2519)
} -- cycle;
\draw[ink,thick] plot coordinates {
(0.0000,0.2519) (0.0667,0.2869) (0.1333,0.3222) (0.2000,0.3579) (0.2667,0.3940)
(0.3333,0.4305) (0.4000,0.4673) (0.4667,0.5046) (0.5333,0.5422) (0.6000,0.5802)
(0.6667,0.6186) (0.7333,0.6575) (0.8000,0.6968) (0.8667,0.7365) (0.9333,0.7766)
(1.0000,0.8173) (1.0667,0.8583) (1.1333,0.8999) (1.2000,0.9419) (1.2667,0.9844)
(1.3333,1.0274) (1.4000,1.0710) (1.4667,1.1150) (1.5333,1.1596) (1.6000,1.2048)
(1.6667,1.2505) (1.7333,1.2968) (1.8000,1.3437) (1.8667,1.3912) (1.9333,1.4393)
(2.0000,1.4880) (2.0667,1.5374) (2.1333,1.5875) (2.2000,1.6383) (2.2667,1.6897)
(2.3333,1.7420) (2.4000,1.7949) (2.4667,1.8487) (2.5333,1.9032) (2.6000,1.9586)
(2.6667,2.0148) (2.7333,2.0719) (2.8000,2.1300) (2.8667,2.1889) (2.9333,2.2489)
(3.0000,2.3099) (3.0667,2.3720) (3.1333,2.4352) (3.2000,2.4995) (3.2667,2.5651)
(3.3333,2.6320) (3.4000,2.7003) (3.4667,2.7700) (3.5333,2.8413) (3.6000,2.9142)
(3.6667,2.9889) (3.7333,3.0657) (3.8000,3.1446) (3.8667,3.2261) (3.9333,3.3108)
(4.0000,3.4000)
};
\draw[ink,thick,dashed] plot coordinates {
(0.0000,0.2519) (0.0667,0.2068) (0.1333,0.1663) (0.2000,0.1304) (0.2667,0.0990)
(0.3333,0.0721) (0.4000,0.0495) (0.4667,0.0312) (0.5333,0.0172) (0.6000,0.0074)
(0.6667,0.0017) (0.7333,0.0000) (0.8000,0.0024) (0.8667,0.0086) (0.9333,0.0188)
(1.0000,0.0327) (1.0667,0.0504) (1.1333,0.0718) (1.2000,0.0967) (1.2667,0.1252)
(1.3333,0.1572) (1.4000,0.1926) (1.4667,0.2313) (1.5333,0.2732) (1.6000,0.3184)
(1.6667,0.3667) (1.7333,0.4181) (1.8000,0.4724) (1.8667,0.5297) (1.9333,0.5898)
(2.0000,0.6527) (2.0667,0.7183) (2.1333,0.7865) (2.2000,0.8573) (2.2667,0.9306)
(2.3333,1.0063) (2.4000,1.0842) (2.4667,1.1645) (2.5333,1.2469) (2.6000,1.3314)
(2.6667,1.4178) (2.7333,1.5062) (2.8000,1.5964) (2.8667,1.6884) (2.9333,1.7820)
(3.0000,1.8771) (3.0667,1.9737) (3.1333,2.0716) (3.2000,2.1708) (3.2667,2.2711)
(3.3333,2.3724) (3.4000,2.4745) (3.4667,2.5774) (3.5333,2.6808) (3.6000,2.7847)
(3.6667,2.8888) (3.7333,2.9928) (3.8000,3.0965) (3.8667,3.1995) (3.9333,3.3012)
(4.0000,3.4000)
};
\draw[black,thin] plot coordinates {
(4.4500,0.0042) (4.4677,0.0042) (4.4677,0.0377) (4.4854,0.0377) (4.4854,0.0699)
(4.5031,0.0699) (4.5031,0.1009) (4.5208,0.1009) (4.5208,0.1304) (4.5385,0.1304)
(4.5385,0.1585) (4.5562,0.1585) (4.5562,0.1849) (4.5738,0.1849) (4.5738,0.2094)
(4.5915,0.2094) (4.5915,0.2314) (4.6092,0.2314) (4.6092,0.2487) (4.6269,0.2487)
(4.6269,0.2624) (4.6446,0.2624) (4.6446,0.2818) (4.6623,0.2818) (4.6623,0.3051)
(4.6800,0.3051) (4.6800,0.3309) (4.6977,0.3309) (4.6977,0.3589) (4.7154,0.3589)
(4.7154,0.3888) (4.7331,0.3888) (4.7331,0.4204) (4.7508,0.4204) (4.7508,0.4537)
(4.7685,0.4537) (4.7685,0.4887) (4.7862,0.4887) (4.7862,0.5251) (4.8038,0.5251)
(4.8038,0.5630) (4.8215,0.5630) (4.8215,0.6023) (4.8392,0.6023) (4.8392,0.6431)
(4.8569,0.6431) (4.8569,0.6852) (4.8746,0.6852) (4.8746,0.7286) (4.8923,0.7286)
(4.8923,0.7733) (4.9100,0.7733) (4.9100,0.8193) (4.9277,0.8193) (4.9277,0.8665)
(4.9454,0.8665) (4.9454,0.9150) (4.9631,0.9150) (4.9631,0.9647) (4.9808,0.9647)
(4.9808,1.0157) (4.9985,1.0157) (4.9985,1.0678) (5.0162,1.0678) (5.0162,1.1211)
(5.0338,1.1211) (5.0338,1.1756) (5.0515,1.1756) (5.0515,1.2312) (5.0692,1.2312)
(5.0692,1.2880) (5.0869,1.2880) (5.0869,1.3460) (5.1046,1.3460) (5.1046,1.4051)
(5.1223,1.4051) (5.1223,1.4653) (5.1400,1.4653) (5.1400,1.5266) (5.1577,1.5266)
(5.1577,1.5890) (5.1754,1.5890) (5.1754,1.6526) (5.1931,1.6526) (5.1931,1.7173)
(5.2108,1.7173) (5.2108,1.7830) (5.2285,1.7830) (5.2285,1.8499) (5.2462,1.8499)
(5.2462,1.9179) (5.2638,1.9179) (5.2638,1.9869) (5.2815,1.9869) (5.2815,2.0570)
(5.2992,2.0570) (5.2992,2.1282) (5.3169,2.1282) (5.3169,2.2005) (5.3346,2.2005)
(5.3346,2.2739) (5.3523,2.2739) (5.3523,2.3484) (5.3700,2.3484) (5.3700,2.4239)
(5.3877,2.4239) (5.3877,2.5005) (5.4054,2.5005) (5.4054,2.5782) (5.4231,2.5782)
(5.4231,2.6569) (5.4408,2.6569) (5.4408,2.7368) (5.4585,2.7368) (5.4585,2.8176)
(5.4762,2.8176) (5.4762,2.8996) (5.4938,2.8996) (5.4938,2.9826) (5.5115,2.9826)
(5.5115,3.0667) (5.5292,3.0667) (5.5292,3.1519) (5.5469,3.1519) (5.5469,3.2381)
(5.5646,3.2381) (5.5646,3.3254) (5.5823,3.3254) (5.5823,3.4138) (5.6000,3.4138)
};
\fill (0.72727,0) circle (2.1pt);
\node[left,font=\footnotesize] at (0,3.4) {$H_\rho=29$};
\node[rotate=90] at (-.48,1.7) {$\lambda/D^3$};
\node[left,font=\footnotesize] at (0,0) {$L_\rho=2$};
\node[above] at (2,3.5) {$\rho=3$};
\node[below] at (2,-.02) {$s$};
\node[below,font=\footnotesize] at (4.45,-.14) {$0$};
\node[below,font=\footnotesize] at (5.025,-.14) {$F_D^{\mathrm{spec}}$};
\node[below,font=\footnotesize] at (5.60,-.14) {$1$};
\node[below] at (0,-.02) {$0$};
\node[below] at (4,-.02) {$1$};
\end{scope}
\begin{scope}[shift={(0,-5.05)}]
\draw[black!40] (0,0) -- (5.6,0) (0,3.4) -- (5.6,3.4);
\draw[black!55] (4.45,0) -- (4.45,3.4) (0,0) -- (0,3.4);
\path[fill=ink!18] plot coordinates {
(0.0000,0.0000) (0.0667,0.0427) (0.1333,0.0856) (0.2000,0.1289) (0.2667,0.1726)
(0.3333,0.2165) (0.4000,0.2608) (0.4667,0.3055) (0.5333,0.3505) (0.6000,0.3958)
(0.6667,0.4415) (0.7333,0.4876) (0.8000,0.5340) (0.8667,0.5808) (0.9333,0.6280)
(1.0000,0.6756) (1.0667,0.7236) (1.1333,0.7720) (1.2000,0.8208) (1.2667,0.8700)
(1.3333,0.9196) (1.4000,0.9697) (1.4667,1.0202) (1.5333,1.0711) (1.6000,1.1225)
(1.6667,1.1744) (1.7333,1.2267) (1.8000,1.2795) (1.8667,1.3328) (1.9333,1.3866)
(2.0000,1.4409) (2.0667,1.4957) (2.1333,1.5511) (2.2000,1.6070) (2.2667,1.6635)
(2.3333,1.7205) (2.4000,1.7782) (2.4667,1.8364) (2.5333,1.8952) (2.6000,1.9547)
(2.6667,2.0148) (2.7333,2.0756) (2.8000,2.1371) (2.8667,2.1992) (2.9333,2.2621)
(3.0000,2.3258) (3.0667,2.3902) (3.1333,2.4554) (3.2000,2.5215) (3.2667,2.5884)
(3.3333,2.6562) (3.4000,2.7250) (3.4667,2.7948) (3.5333,2.8656) (3.6000,2.9376)
(3.6667,3.0107) (3.7333,3.0852) (3.8000,3.1610) (3.8667,3.2385) (3.9333,3.3179)
(4.0000,3.4000) (4.0000,3.4000) (3.9333,3.3128) (3.8667,3.2243) (3.8000,3.1354)
(3.7333,3.0464) (3.6667,2.9575) (3.6000,2.8687) (3.5333,2.7804) (3.4667,2.6925)
(3.4000,2.6052) (3.3333,2.5185) (3.2667,2.4325) (3.2000,2.3473) (3.1333,2.2629)
(3.0667,2.1794) (3.0000,2.0969) (2.9333,2.0153) (2.8667,1.9348) (2.8000,1.8554)
(2.7333,1.7771) (2.6667,1.7000) (2.6000,1.6241) (2.5333,1.5495) (2.4667,1.4762)
(2.4000,1.4042) (2.3333,1.3337) (2.2667,1.2645) (2.2000,1.1968) (2.1333,1.1306)
(2.0667,1.0659) (2.0000,1.0028) (1.9333,0.9413) (1.8667,0.8815) (1.8000,0.8233)
(1.7333,0.7668) (1.6667,0.7121) (1.6000,0.6591) (1.5333,0.6079) (1.4667,0.5586)
(1.4000,0.5111) (1.3333,0.4656) (1.2667,0.4219) (1.2000,0.3803) (1.1333,0.3406)
(1.0667,0.3029) (1.0000,0.2673) (0.9333,0.2338) (0.8667,0.2024) (0.8000,0.1732)
(0.7333,0.1461) (0.6667,0.1212) (0.6000,0.0986) (0.5333,0.0782) (0.4667,0.0601)
(0.4000,0.0443) (0.3333,0.0309) (0.2667,0.0198) (0.2000,0.0112) (0.1333,0.0050)
(0.0667,0.0013) (0.0000,0.0000)
} -- cycle;
\draw[ink,thick] plot coordinates {
(0.0000,0.0000) (0.0667,0.0427) (0.1333,0.0856) (0.2000,0.1289) (0.2667,0.1726)
(0.3333,0.2165) (0.4000,0.2608) (0.4667,0.3055) (0.5333,0.3505) (0.6000,0.3958)
(0.6667,0.4415) (0.7333,0.4876) (0.8000,0.5340) (0.8667,0.5808) (0.9333,0.6280)
(1.0000,0.6756) (1.0667,0.7236) (1.1333,0.7720) (1.2000,0.8208) (1.2667,0.8700)
(1.3333,0.9196) (1.4000,0.9697) (1.4667,1.0202) (1.5333,1.0711) (1.6000,1.1225)
(1.6667,1.1744) (1.7333,1.2267) (1.8000,1.2795) (1.8667,1.3328) (1.9333,1.3866)
(2.0000,1.4409) (2.0667,1.4957) (2.1333,1.5511) (2.2000,1.6070) (2.2667,1.6635)
(2.3333,1.7205) (2.4000,1.7782) (2.4667,1.8364) (2.5333,1.8952) (2.6000,1.9547)
(2.6667,2.0148) (2.7333,2.0756) (2.8000,2.1371) (2.8667,2.1992) (2.9333,2.2621)
(3.0000,2.3258) (3.0667,2.3902) (3.1333,2.4554) (3.2000,2.5215) (3.2667,2.5884)
(3.3333,2.6562) (3.4000,2.7250) (3.4667,2.7948) (3.5333,2.8656) (3.6000,2.9376)
(3.6667,3.0107) (3.7333,3.0852) (3.8000,3.1610) (3.8667,3.2385) (3.9333,3.3179)
(4.0000,3.4000)
};
\draw[ink,thick,dashed] plot coordinates {
(0.0000,0.0000) (0.0667,0.0013) (0.1333,0.0050) (0.2000,0.0112) (0.2667,0.0198)
(0.3333,0.0309) (0.4000,0.0443) (0.4667,0.0601) (0.5333,0.0782) (0.6000,0.0986)
(0.6667,0.1212) (0.7333,0.1461) (0.8000,0.1732) (0.8667,0.2024) (0.9333,0.2338)
(1.0000,0.2673) (1.0667,0.3029) (1.1333,0.3406) (1.2000,0.3803) (1.2667,0.4219)
(1.3333,0.4656) (1.4000,0.5111) (1.4667,0.5586) (1.5333,0.6079) (1.6000,0.6591)
(1.6667,0.7121) (1.7333,0.7668) (1.8000,0.8233) (1.8667,0.8815) (1.9333,0.9413)
(2.0000,1.0028) (2.0667,1.0659) (2.1333,1.1306) (2.2000,1.1968) (2.2667,1.2645)
(2.3333,1.3337) (2.4000,1.4042) (2.4667,1.4762) (2.5333,1.5495) (2.6000,1.6241)
(2.6667,1.7000) (2.7333,1.7771) (2.8000,1.8554) (2.8667,1.9348) (2.9333,2.0153)
(3.0000,2.0969) (3.0667,2.1794) (3.1333,2.2629) (3.2000,2.3473) (3.2667,2.4325)
(3.3333,2.5185) (3.4000,2.6052) (3.4667,2.6925) (3.5333,2.7804) (3.6000,2.8687)
(3.6667,2.9575) (3.7333,3.0464) (3.8000,3.1354) (3.8667,3.2243) (3.9333,3.3128)
(4.0000,3.4000)
};
\draw[black,thin] plot coordinates {
(4.4500,-0.0033) (4.4677,-0.0033) (4.4677,0.0083) (4.4854,0.0083) (4.4854,0.0251)
(4.5031,0.0251) (4.5031,0.0451) (4.5208,0.0451) (4.5208,0.0676) (4.5385,0.0676)
(4.5385,0.0922) (4.5562,0.0922) (4.5562,0.1187) (4.5738,0.1187) (4.5738,0.1469)
(4.5915,0.1469) (4.5915,0.1768) (4.6092,0.1768) (4.6092,0.2081) (4.6269,0.2081)
(4.6269,0.2408) (4.6446,0.2408) (4.6446,0.2748) (4.6623,0.2748) (4.6623,0.3101)
(4.6800,0.3101) (4.6800,0.3467) (4.6977,0.3467) (4.6977,0.3844) (4.7154,0.3844)
(4.7154,0.4232) (4.7331,0.4232) (4.7331,0.4632) (4.7508,0.4632) (4.7508,0.5042)
(4.7685,0.5042) (4.7685,0.5463) (4.7862,0.5463) (4.7862,0.5894) (4.8038,0.5894)
(4.8038,0.6335) (4.8215,0.6335) (4.8215,0.6786) (4.8392,0.6786) (4.8392,0.7246)
(4.8569,0.7246) (4.8569,0.7716) (4.8746,0.7716) (4.8746,0.8195) (4.8923,0.8195)
(4.8923,0.8684) (4.9100,0.8684) (4.9100,0.9182) (4.9277,0.9182) (4.9277,0.9688)
(4.9454,0.9688) (4.9454,1.0203) (4.9631,1.0203) (4.9631,1.0727) (4.9808,1.0727)
(4.9808,1.1260) (4.9985,1.1260) (4.9985,1.1801) (5.0162,1.1801) (5.0162,1.2351)
(5.0338,1.2351) (5.0338,1.2909) (5.0515,1.2909) (5.0515,1.3475) (5.0692,1.3475)
(5.0692,1.4050) (5.0869,1.4050) (5.0869,1.4632) (5.1046,1.4632) (5.1046,1.5223)
(5.1223,1.5223) (5.1223,1.5822) (5.1400,1.5822) (5.1400,1.6429) (5.1577,1.6429)
(5.1577,1.7043) (5.1754,1.7043) (5.1754,1.7666) (5.1931,1.7666) (5.1931,1.8296)
(5.2108,1.8296) (5.2108,1.8935) (5.2285,1.8935) (5.2285,1.9581) (5.2462,1.9581)
(5.2462,2.0234) (5.2638,2.0234) (5.2638,2.0896) (5.2815,2.0896) (5.2815,2.1565)
(5.2992,2.1565) (5.2992,2.2241) (5.3169,2.2241) (5.3169,2.2926) (5.3346,2.2926)
(5.3346,2.3617) (5.3523,2.3617) (5.3523,2.4317) (5.3700,2.4317) (5.3700,2.5024)
(5.3877,2.5024) (5.3877,2.5738) (5.4054,2.5738) (5.4054,2.6460) (5.4231,2.6460)
(5.4231,2.7189) (5.4408,2.7189) (5.4408,2.7925) (5.4585,2.7925) (5.4585,2.8669)
(5.4762,2.8669) (5.4762,2.9421) (5.4938,2.9421) (5.4938,3.0179) (5.5115,3.0179)
(5.5115,3.0945) (5.5292,3.0945) (5.5292,3.1719) (5.5469,3.1719) (5.5469,3.2500)
(5.5646,3.2500) (5.5646,3.3288) (5.5823,3.3288) (5.5823,3.4083) (5.6000,3.4083)
};
\fill (0.00000,0) circle (2.1pt);
\node[left,font=\footnotesize] at (0,3.4) {$H_\rho=68$};
\node[rotate=90] at (-.48,1.7) {$\lambda/D^3$};
\node[left,font=\footnotesize] at (0,0) {$L_\rho=4$};
\node[above] at (2,3.5) {$\rho=6$};
\node[below] at (2,-.02) {$s$};
\node[below,font=\footnotesize] at (4.45,-.14) {$0$};
\node[below,font=\footnotesize] at (5.025,-.14) {$F_D^{\mathrm{spec}}$};
\node[below,font=\footnotesize] at (5.60,-.14) {$1$};
\node[below] at (0,-.02) {$0$};
\node[below] at (4,-.02) {$1$};
\end{scope}
\begin{scope}[shift={(7.95,-5.05)}]
\draw[black!40] (0,0) -- (5.6,0) (0,3.4) -- (5.6,3.4);
\draw[black!55] (4.45,0) -- (4.45,3.4) (0,0) -- (0,3.4);
\path[fill=ink!18] plot coordinates {
(0.0000,0.0000) (0.0667,0.0454) (0.1333,0.0911) (0.2000,0.1371) (0.2667,0.1834)
(0.3333,0.2299) (0.4000,0.2767) (0.4667,0.3238) (0.5333,0.3713) (0.6000,0.4190)
(0.6667,0.4670) (0.7333,0.5153) (0.8000,0.5639) (0.8667,0.6129) (0.9333,0.6621)
(1.0000,0.7117) (1.0667,0.7616) (1.1333,0.8118) (1.2000,0.8624) (1.2667,0.9133)
(1.3333,0.9646) (1.4000,1.0162) (1.4667,1.0682) (1.5333,1.1205) (1.6000,1.1732)
(1.6667,1.2263) (1.7333,1.2798) (1.8000,1.3336) (1.8667,1.3879) (1.9333,1.4425)
(2.0000,1.4976) (2.0667,1.5530) (2.1333,1.6089) (2.2000,1.6653) (2.2667,1.7220)
(2.3333,1.7792) (2.4000,1.8369) (2.4667,1.8950) (2.5333,1.9537) (2.6000,2.0128)
(2.6667,2.0724) (2.7333,2.1325) (2.8000,2.1931) (2.8667,2.2543) (2.9333,2.3160)
(3.0000,2.3783) (3.0667,2.4412) (3.1333,2.5047) (3.2000,2.5688) (3.2667,2.6336)
(3.3333,2.6990) (3.4000,2.7651) (3.4667,2.8320) (3.5333,2.8996) (3.6000,2.9680)
(3.6667,3.0373) (3.7333,3.1075) (3.8000,3.1787) (3.8667,3.2510) (3.9333,3.3246)
(4.0000,3.4000) (4.0000,3.4000) (3.9333,3.3214) (3.8667,3.2422) (3.8000,3.1628)
(3.7333,3.0835) (3.6667,3.0043) (3.6000,2.9254) (3.5333,2.8468) (3.4667,2.7687)
(3.4000,2.6910) (3.3333,2.6138) (3.2667,2.5372) (3.2000,2.4612) (3.1333,2.3858)
(3.0667,2.3110) (3.0000,2.2370) (2.9333,2.1636) (2.8667,2.0911) (2.8000,2.0193)
(2.7333,1.9483) (2.6667,1.8782) (2.6000,1.8089) (2.5333,1.7405) (2.4667,1.6730)
(2.4000,1.6065) (2.3333,1.5409) (2.2667,1.4763) (2.2000,1.4127) (2.1333,1.3501)
(2.0667,1.2885) (2.0000,1.2281) (1.9333,1.1686) (1.8667,1.1103) (1.8000,1.0532)
(1.7333,0.9971) (1.6667,0.9423) (1.6000,0.8886) (1.5333,0.8361) (1.4667,0.7848)
(1.4000,0.7348) (1.3333,0.6860) (1.2667,0.6385) (1.2000,0.5922) (1.1333,0.5473)
(1.0667,0.5037) (1.0000,0.4614) (0.9333,0.4206) (0.8667,0.3810) (0.8000,0.3429)
(0.7333,0.3062) (0.6667,0.2709) (0.6000,0.2370) (0.5333,0.2046) (0.4667,0.1737)
(0.4000,0.1443) (0.3333,0.1164) (0.2667,0.0900) (0.2000,0.0652) (0.1333,0.0419)
(0.0667,0.0201) (0.0000,0.0000)
} -- cycle;
\draw[ink,thick] plot coordinates {
(0.0000,0.0000) (0.0667,0.0454) (0.1333,0.0911) (0.2000,0.1371) (0.2667,0.1834)
(0.3333,0.2299) (0.4000,0.2767) (0.4667,0.3238) (0.5333,0.3713) (0.6000,0.4190)
(0.6667,0.4670) (0.7333,0.5153) (0.8000,0.5639) (0.8667,0.6129) (0.9333,0.6621)
(1.0000,0.7117) (1.0667,0.7616) (1.1333,0.8118) (1.2000,0.8624) (1.2667,0.9133)
(1.3333,0.9646) (1.4000,1.0162) (1.4667,1.0682) (1.5333,1.1205) (1.6000,1.1732)
(1.6667,1.2263) (1.7333,1.2798) (1.8000,1.3336) (1.8667,1.3879) (1.9333,1.4425)
(2.0000,1.4976) (2.0667,1.5530) (2.1333,1.6089) (2.2000,1.6653) (2.2667,1.7220)
(2.3333,1.7792) (2.4000,1.8369) (2.4667,1.8950) (2.5333,1.9537) (2.6000,2.0128)
(2.6667,2.0724) (2.7333,2.1325) (2.8000,2.1931) (2.8667,2.2543) (2.9333,2.3160)
(3.0000,2.3783) (3.0667,2.4412) (3.1333,2.5047) (3.2000,2.5688) (3.2667,2.6336)
(3.3333,2.6990) (3.4000,2.7651) (3.4667,2.8320) (3.5333,2.8996) (3.6000,2.9680)
(3.6667,3.0373) (3.7333,3.1075) (3.8000,3.1787) (3.8667,3.2510) (3.9333,3.3246)
(4.0000,3.4000)
};
\draw[ink,thick,dashed] plot coordinates {
(0.0000,0.0000) (0.0667,0.0201) (0.1333,0.0419) (0.2000,0.0652) (0.2667,0.0900)
(0.3333,0.1164) (0.4000,0.1443) (0.4667,0.1737) (0.5333,0.2046) (0.6000,0.2370)
(0.6667,0.2709) (0.7333,0.3062) (0.8000,0.3429) (0.8667,0.3810) (0.9333,0.4206)
(1.0000,0.4614) (1.0667,0.5037) (1.1333,0.5473) (1.2000,0.5922) (1.2667,0.6385)
(1.3333,0.6860) (1.4000,0.7348) (1.4667,0.7848) (1.5333,0.8361) (1.6000,0.8886)
(1.6667,0.9423) (1.7333,0.9971) (1.8000,1.0532) (1.8667,1.1103) (1.9333,1.1686)
(2.0000,1.2281) (2.0667,1.2885) (2.1333,1.3501) (2.2000,1.4127) (2.2667,1.4763)
(2.3333,1.5409) (2.4000,1.6065) (2.4667,1.6730) (2.5333,1.7405) (2.6000,1.8089)
(2.6667,1.8782) (2.7333,1.9483) (2.8000,2.0193) (2.8667,2.0911) (2.9333,2.1636)
(3.0000,2.2370) (3.0667,2.3110) (3.1333,2.3858) (3.2000,2.4612) (3.2667,2.5372)
(3.3333,2.6138) (3.4000,2.6910) (3.4667,2.7687) (3.5333,2.8468) (3.6000,2.9254)
(3.6667,3.0043) (3.7333,3.0835) (3.8000,3.1628) (3.8667,3.2422) (3.9333,3.3214)
(4.0000,3.4000)
};
\draw[black,thin] plot coordinates {
(4.4500,-0.0006) (4.4677,-0.0006) (4.4677,0.0279) (4.4854,0.0279) (4.4854,0.0578)
(4.5031,0.0578) (4.5031,0.0889) (4.5208,0.0889) (4.5208,0.1212) (4.5385,0.1212)
(4.5385,0.1546) (4.5562,0.1546) (4.5562,0.1890) (4.5738,0.1890) (4.5738,0.2244)
(4.5915,0.2244) (4.5915,0.2608) (4.6092,0.2608) (4.6092,0.2981) (4.6269,0.2981)
(4.6269,0.3363) (4.6446,0.3363) (4.6446,0.3754) (4.6623,0.3754) (4.6623,0.4153)
(4.6800,0.4153) (4.6800,0.4561) (4.6977,0.4561) (4.6977,0.4976) (4.7154,0.4976)
(4.7154,0.5400) (4.7331,0.5400) (4.7331,0.5831) (4.7508,0.5831) (4.7508,0.6269)
(4.7685,0.6269) (4.7685,0.6715) (4.7862,0.6715) (4.7862,0.7169) (4.8038,0.7169)
(4.8038,0.7630) (4.8215,0.7630) (4.8215,0.8097) (4.8392,0.8097) (4.8392,0.8572)
(4.8569,0.8572) (4.8569,0.9053) (4.8746,0.9053) (4.8746,0.9542) (4.8923,0.9542)
(4.8923,1.0037) (4.9100,1.0037) (4.9100,1.0538) (4.9277,1.0538) (4.9277,1.1047)
(4.9454,1.1047) (4.9454,1.1562) (4.9631,1.1562) (4.9631,1.2083) (4.9808,1.2083)
(4.9808,1.2610) (4.9985,1.2610) (4.9985,1.3144) (5.0162,1.3144) (5.0162,1.3684)
(5.0338,1.3684) (5.0338,1.4231) (5.0515,1.4231) (5.0515,1.4783) (5.0692,1.4783)
(5.0692,1.5342) (5.0869,1.5342) (5.0869,1.5907) (5.1046,1.5907) (5.1046,1.6477)
(5.1223,1.6477) (5.1223,1.7054) (5.1400,1.7054) (5.1400,1.7637) (5.1577,1.7637)
(5.1577,1.8225) (5.1754,1.8225) (5.1754,1.8820) (5.1931,1.8820) (5.1931,1.9420)
(5.2108,1.9420) (5.2108,2.0026) (5.2285,2.0026) (5.2285,2.0638) (5.2462,2.0638)
(5.2462,2.1256) (5.2638,2.1256) (5.2638,2.1880) (5.2815,2.1880) (5.2815,2.2509)
(5.2992,2.2509) (5.2992,2.3144) (5.3169,2.3144) (5.3169,2.3784) (5.3346,2.3784)
(5.3346,2.4430) (5.3523,2.4430) (5.3523,2.5082) (5.3700,2.5082) (5.3700,2.5739)
(5.3877,2.5739) (5.3877,2.6402) (5.4054,2.6402) (5.4054,2.7071) (5.4231,2.7071)
(5.4231,2.7745) (5.4408,2.7745) (5.4408,2.8424) (5.4585,2.8424) (5.4585,2.9109)
(5.4762,2.9109) (5.4762,2.9800) (5.4938,2.9800) (5.4938,3.0496) (5.5115,3.0496)
(5.5115,3.1197) (5.5292,3.1197) (5.5292,3.1904) (5.5469,3.1904) (5.5469,3.2616)
(5.5646,3.2616) (5.5646,3.3334) (5.5823,3.3334) (5.5823,3.4057) (5.6000,3.4057)
};
\fill (0.00000,0) circle (2.1pt);
\node[left,font=\footnotesize] at (0,3.4) {$H_\rho=125$};
\node[rotate=90] at (-.48,1.7) {$\lambda/D^3$};
\node[left,font=\footnotesize] at (0,0) {$L_\rho=4$};
\node[above] at (2,3.5) {$\rho=9$};
\node[below] at (2,-.02) {$s$};
\node[below,font=\footnotesize] at (4.45,-.14) {$0$};
\node[below,font=\footnotesize] at (5.025,-.14) {$F_D^{\mathrm{spec}}$};
\node[below,font=\footnotesize] at (5.60,-.14) {$1$};
\node[below] at (0,-.02) {$0$};
\node[below] at (4,-.02) {$1$};
\end{scope}
\end{tikzpicture}
\caption{The vertical coordinate is the scaled spectral value.
In each panel the solid and dashed curves show
\(b(\rho,s)+2a(\rho,s)\) and \(b(\rho,s)-2a(\rho,s)\).
The dot marks the minimizing site. At the same height \(x\), the
horizontal coordinate on the right gives the empirical spectral CDF
\(F_D^{\mathrm{spec}}(x)=\#\{j:\lambda_j/D^3\le x\}/(D+1)\).
Horizontal segments mark its jumps. The staircase starts and ends at
the two extreme eigenvalues, which can lie beyond the gray lines.
Here \(D=64,\ m=\rho D,\ e=t=0\). Vertical scales vary by panel.}
\label{fig:bands}
\end{figure}

\section{The limiting spectral distribution}\label{sec:distribution}

Write \(L_\rho,H_\rho\) for the minimum and maximum in
Theorem~\ref{thm:bands}, respectively. Define
\[
 B_\rho(s,u)=b(\rho,s)+2a(\rho,s)\cos u.
\]
\begin{theorem}\label{thm:weak}
Let \(D\to\infty\) with \(m>-1\), \(m/D\to\rho\),
\(e\in\{0,1\}\), \(t=o(D^2)\) and \eqref{eq:sharp} at every degree.
All parameters may depend on \(D\).
For each \(\varepsilon>0\), all the scaled eigenvalues \(\lambda_j/D^3\)
lie in \((L_\rho-\varepsilon,H_\rho+\varepsilon)\) for all sufficiently
large \(D\). For every continuous function \(\varphi\colon\mathbb R\to\mathbb R\),
\begin{equation}\label{eq:weak}
 \lim_{D\to\infty}\frac1{D+1}\sum_{j=0}^{D}\varphi(\lambda_j/D^3)
 =\int_0^1\frac1\pi\int_0^\pi \varphi(B_\rho(s,u))\,du\,ds.
\end{equation}
Thus the empirical spectral measures converge weakly to the law of
\(B_\rho(S,U)\) for independent uniform variables \(S\) on \([0,1]\)
and \(U\) on \([0,\pi]\).
\end{theorem}

Write \(K=J/D^3\), with diagonal entries \(\delta_k\) and
\(\alpha_k=K_{k-1,k}=a_{k-1}/D^3\) for \(1\le k\le D\).
For row estimates set \(\alpha_0=\alpha_{D+1}=0\).
\begin{proof}
Take a component of maximal absolute value in an eigenvector. The
corresponding row of the eigenvalue equation gives
\begin{equation}\label{eq:row}
 |\lambda_j/D^3-\delta_k|\leq \alpha_k+\alpha_{k+1}.
\end{equation}
For any sequence of such rows, pass to a subsequence with \(k/D\to s\).
By Lemma~\ref{lem:scaling}, the diagonal tends to \(b=b(\rho,s)\)
and both adjacent entries tend to \(a=a(\rho,s)\), including at
the endpoints where \(a=0\). This rules out any subsequence violating
the claimed inclusion.

For the moments use the test vector \(w_i=\cos((i-p)u)\).
At \(p=k\), averaging \((K^\ell w)_k\) over the angle will select
\((K^\ell)_{kk}\). First allow any \(p\in\{0,\ldots,D\}\) and keep
it fixed during the induction as the row moves to a neighbor.

The product \((K^\ell w)_k\) sums over paths of
length \(\ell\) from \(k\) with steps \(0,\pm1\), multiplying the
matrix entries along the path and the value of \(w\) at its endpoint.
For every fixed integer \(\ell\ge0\), if \(k/D\to s\) then
\begin{equation}\label{eq:walk}
 (K^\ell w)_k-B_\rho(s,u)^\ell w_k\longrightarrow0
\end{equation}
uniformly over \(p\) and \(0\le u\le\pi\). It suffices to let \(p\)
vary arbitrarily and to test every convergent sequence of angles, since
any sequence violating uniformity has a subsequence on which the angles
converge. The assertion holds identically for \(\ell=0\). In the induction step each existing neighbor has the same
limiting site \(s\). Its error is multiplied by a bounded coefficient.
Extending the cosine formula to indices outside the matrix, use
\(w_{k-1}+w_{k+1}=2\cos(u)w_k\). The remaining error is
\[
 B_\rho(s,u)^\ell\big((\delta_k-b)w_k+
 (\alpha_k-a)w_{k-1}+(\alpha_{k+1}-a)w_{k+1}\big),
\]
which tends uniformly to zero. At the boundary the missing neighbor
has coefficient zero in the matrix and \(a=0\) in the limit.

Set \(p=k\) and average in \(u\). The average of \(w_i\) vanishes unless
\(i=k\), in which case it equals one. Only closed walks remain, giving
\[
 (K^\ell)_{kk}\ \longrightarrow\
 G_\ell(s)=\frac1\pi\int_0^\pi B_\rho(s,u)^\ell\,du .
\]
The function \(G_\ell\) is continuous. Divide \([0,1]\) into \(D+1\)
equal cells. For \(0\le k\le D\), the cell
\([k/(D+1),(k+1)/(D+1)]\) contains \(k/D\). The difference
between \((K^\ell)_{kk}\) and \(G_\ell(x)\) tends uniformly to zero for
\(x\) in cell \(k\), since otherwise exceptional cells have a subsequence
with \(k/D\) convergent and \(x\) tending to the same limit. Integrating
over the cells yields
\[
 \frac1{D+1}\sum_{j=0}^D(\lambda_j/D^3)^\ell
 =\frac{\operatorname{tr}(K^\ell)}{D+1}
 \longrightarrow\int_0^1 G_\ell(s)\,ds .
\]
This proves \eqref{eq:weak} for polynomials. The interval
\([L_\rho-1,H_\rho+1]\) contains the range of \(B_\rho\) and eventually
all scaled eigenvalues. Uniform polynomial approximation on that interval
proves the assertion for continuous \(\varphi\).
\end{proof}

\begin{remark}\label{rem:arrays}
Here are the reductions to two results on varying matrices.
In \cite[Theorems~1.4 and~1.10]{KVA}, take \(n=D+1,\ N=D\), so
\(n/N\to1\). Use \(\widetilde b_k=\delta_k\) and
\(\widetilde a_k=\alpha_k\) through \(k=D\). For \(k>D\) take
\(\widetilde b_k=H_\rho,\ \widetilde a_k=1/D\).
Expanding the characteristic determinant of each leading block
along its last row gives
\[
 Q_0=1,\quad Q_1=x-\widetilde b_0,\qquad
 Q_{k+1}=(x-\widetilde b_k)Q_k-\widetilde a_k^2 Q_{k-1}\quad(k\ge1).
\]
Dividing \(Q_k\) by \(\prod_{i=1}^k\widetilde a_i>0\)
gives the recurrence of Kuijlaars and Van Assche. At \(k=n\) its
zeros are precisely the eigenvalues of \(K\).
The extension matches \(b(\rho,1)=H_\rho,\ a(\rho,1)=0\) in the limit,
with both functions continued constantly to \(s>1\).
Lemma~\ref{lem:scaling} includes \(s=0\) as required for the extreme
zeros. Compare the row bound in \cite[(3.9)]{KVA}.

For \(a>0\) the substitution \(x=b+2a\cos u\) converts the arcsine
average on \([b-2a,b+2a]\) to the angular average used here.
At \(a=0\) both evaluate the test function at \(b\).
By the row bounds we can first cut off continuous tests outside a
compact neighborhood of the limiting interval. To allow repeated
or missing dimensions, pass from any subsequence to strictly
increasing dimensions and fill gaps with \(m=\rho D,\ e=t=0\).
This preserves the hypotheses. The limits on the filled sequence
therefore give the same limits on the original sequence.

The same filling works for \cite[Theorem~6]{Shapiro}.
The matrices have bandwidth one on each side and bounded entries.
Compactness and the moving-site limits give uniform approximation
along each diagonal by its continuous limit. For \(k\in\mathbb Z\),
\[
 [z^k]\bigl(b+a(z+z^{-1})\bigr)^\ell
 =\frac1\pi\int_0^\pi B_\rho(s,u)^\ell\cos(ku)\,du .
\]
Indeed both sides start at \(\mathbf 1_{k=0}\) for \(\ell=0\)
and obey the same recurrence by the cosine addition formula.
Thus the constant coefficient in the trace formula is \(G_\ell(s)\).
\end{remark}

\section{Ordered eigenvalues and the two edges}\label{sec:quantile}

Let \(F_\rho(x)\) denote the distribution function of the law in
Theorem~\ref{thm:weak}, with the convention \(\Pr(B_\rho(S,U)\le x)\).
\begin{theorem}\label{thm:quantile}
The limiting law is atomless with support \([L_\rho,H_\rho]\).
For \(0\le\theta\le1\) let \(\Lambda(\rho,\theta)\) be the unique point in
that interval satisfying \(F_\rho(\Lambda(\rho,\theta))=\theta\).
Under the hypotheses of Theorem~\ref{thm:weak}, if \(j/D\to\theta\), then
\[
 \frac{\lambda_j}{D^3}\longrightarrow\Lambda(\rho,\theta).
\]
In particular \(\Lambda(\rho,0)=L_\rho\) and
\(\Lambda(\rho,1)=H_\rho\), with the explicit values of
Theorem~\ref{thm:bands}. This covers fixed ranks from either end and,
more generally, all ranks within \(o(D)\) of that end.
\end{theorem}

\begin{proof}
Use normalized area on the open rectangle \(0<s<1,\ 0<u<\pi\).
For each \(s\), the section of a level set of \(B_\rho\) contains at
most one point, since \(a(\rho,s)>0\) and cosine is strictly decreasing.
Thus each level has area zero. By dominated convergence \(F_\rho\)
is continuous. The image lies in \([L_\rho,H_\rho]\). To see that every
interior interval has positive mass, let \(s_*\) be the minimizing site
of Theorem~\ref{thm:bands} and consider
\[
  (s,u)=\big((1-v)s_*+v,(1-v)\pi\big),\qquad 0\le v\le 1 .
\]
The values at the two ends are \(L_\rho\) and \(H_\rho\). The open
segment lies inside the rectangle, so the inverse image of every open
subinterval of \((L_\rho,H_\rho)\) contains a nonempty open set.
Consequently \(F_\rho\) increases strictly from zero to one on the
stated support.

For \(x_1<x_2\), use the function equal to one on
\((-\infty,x_1]\), zero on \([x_2,\infty)\) and linear in between.
Its limiting average lies between \(F_\rho(x_1)\) and \(F_\rho(x_2)\).
Put \(q=\Lambda(\rho,\theta)\). If \(L_\rho\le x_1<x_2<q\), this
average is less than \(\theta\). Whenever \(\lambda_j/D^3\le x_1\)
the empirical average is at least \((j+1)/(D+1)\to\theta\).
By \eqref{eq:weak}, eventually \(\lambda_j/D^3>x_1\).
If \(q<x_1<x_2\le H_\rho\), the limiting average exceeds \(\theta\),
whereas \(\lambda_j/D^3\ge x_2\) would force the empirical average
to be at most \(j/(D+1)\). Thus eventually \(\lambda_j/D^3<x_2\).
Together with the uniform bounds in Theorem~\ref{thm:weak}, the same
argument gives convergence when \(q\) is an endpoint.
\end{proof}

\section{The zero law of a single eigenpolynomial}\label{sec:measures}

The \(D+1\) eigenvalues in \eqref{eq:weak} label \(D+1\) different
polynomials. We now keep one label at each degree and count the \(D\)
zeros of that polynomial. The spectral quantile selects the constant
in the equation for its limiting zero law.

\begin{theorem}[Joint limit]\label{thm:measure}
Let \(D\to\infty\) with \(m>-1\), \(m/D\to\rho\),
\(e\in\{0,1\}\), \(t=o(D^2)\), \eqref{eq:sharp} and
\(j/D\to\theta\in[0,1]\). All parameters may depend on \(D\).
For the zeros \(r_1,\ldots,r_D\) in the \(X\)-coordinate of the monic
eigenpolynomial of \(\lambda_j\), put
\[
 \nu_{D,j}=\frac{1}{D}\sum_{i=1}^D\delta_{r_i-4}.
\]
Then
\[
 \left(\frac{\lambda_j}{D^3},\nu_{D,j}\right)
   \longrightarrow \big(\Lambda(\rho,\theta),\nu_{\rho,\theta}\big)
\]
with weak convergence in the measure coordinate. The limit
\(\nu=\nu_{\rho,\theta}\) is the unique probability measure on \(\mathbb R\) with
\(\nu([-4,\infty))=1\) whose Cauchy transform
\(G(y)=\int (y-u)^{-1}\,d\nu(u)\) satisfies
\begin{equation}\label{eq:cauchy}
 \begin{aligned}
 0={}&-y^2 X^2 G(y)^3+yX(3X+4\rho)G(y)^2\\
     &+y(\rho^2-3X)G(y)+X-\Lambda(\rho,\theta),
 \qquad X=y+4 ,
 \end{aligned}
\end{equation}
for \(y\in\mathbb C\setminus[-4,\infty)\). It has no atoms, and
\[
 \nu((-4,0))=\theta,\qquad \nu((0,\infty))=1-\theta .
\]
\end{theorem}

\begin{proof}
Write \(\Lambda=\Lambda(\rho,\theta)\). We first work on a compact
interval so that no bound on the largest zero is needed.

\smallskip\noindent\emph{The equation for a subsequential limit.}
Replace each zero \(r_i>0\) by \(z_i=1/(1+r_i)\). On the compact interval
\([0,1]\), every subsequence of these empirical probability measures has
a further weakly convergent subsequence. Write \(\sigma\) for its limit.
The point \(z=0\) represents infinity. For \(X\notin[0,\infty)\) the kernel
\[
 k_X(z)=\frac{z}{(X+1)z-1}
\]
is continuous even at \(z=0\), and \(k_X(z_i)=1/(X-r_i)\).
Write \(S_k=D^{-1}\sum_i k_X(z_i)^k\), \(h=1/D\), and let \(f\) denote
the monic eigenpolynomial in \(X\). Differentiating its product of linear
factors gives the exact identities
\begin{equation}\label{eq:jets}
 \frac{f'}{Df}=S_1,\qquad
 \frac{f''}{D^2f}=S_1^2-hS_2,\qquad
 \frac{f'''}{D^3f}=S_1^3-3hS_1S_2+2h^2S_3 .
\end{equation}
Indeed, derivatives of order \(k\) select ordered tuples of distinct
factors. At order three the three equal-pair conditions subtract the
all-equal tuples three times, so two copies must be added back.
All three averages converge by continuity of the kernels. Divide
\eqref{eq:op} with \(\mathcal P_t f=\lambda_j f\) by \(D^3 f\).
The coefficients \(B/D\) and \(C_t/D^2\) tend to
\(X(X-4)(3X+4\rho)\) and \((X-4)(\rho^2-3X)\), respectively. The extra term \(tX/D^2\) vanishes.
Theorem~\ref{thm:quantile} and \eqref{eq:jets} give \eqref{eq:cauchy}
with \(G(y)=\int k_X\,d\sigma\) for now.

\smallskip\noindent\emph{Mass at infinity and uniqueness.}
For \(\kappa>0\), take \(X=-1/\kappa\) and put
\[
 q_\kappa=XG(X-4)=\int_{[0,1]}\frac{z}{z+\kappa(1-z)}\,d\sigma(z)\in[0,1].
\]
Multiplication of \eqref{eq:cauchy} by \(-\kappa\) gives \(R_\kappa(q_\kappa)=0\), where
\begin{equation}\label{eq:residual}
 \begin{aligned}
 R_\kappa(q)={}&-(1+4\kappa)^2q^3+(1+4\kappa)(3-4\rho \kappa)q^2\\
          &-(1+4\kappa)(3+\rho^2\kappa)q+1+\Lambda \kappa .
 \end{aligned}
\end{equation}
Let \(\kappa\downarrow0\). Dominated convergence gives \(q_\kappa\to\sigma((0,1])\).
Since \(R_0(q)=(1-q)^3\), the limit is one. Thus \(\sigma(\{0\})=0\).

For \(q,q'\in[0,1]\) the difference \(R_\kappa(q)-R_\kappa(q')\) equals
\(-(1+4\kappa)(q-q')\) times
\[
 \begin{aligned}
 &(1-q)^2+(1-q)(1-q')+(1-q')^2\\
 &\qquad+4\kappa(q^2+qq'+q'^2)+4\rho \kappa(q+q')+\rho^2 \kappa .
 \end{aligned}
\]
The displayed sum is strictly positive for \(\kappa>0\).
Its first line vanishes only at \(q=q'=1\), where the second is
positive. Hence \(q_\kappa\) is uniquely specified for every \(\kappa>0\).

Values of \(q_\kappa\) near \(\kappa=0\) ruled out mass at infinity.
To recover the moments, now let \(\kappa\) approach \(1\) from above.
For \(0\le v\le1/2\) put \(M_k(v)=\int z^k/(1-vz)\,d\sigma(z)\).
At \(\kappa=(1-v)^{-1}\) the denominator \(z+\kappa(1-z)\) equals
\((1-vz)/(1-v)\), so \(q_\kappa=(1-v)M_1(v)\). Starting at \(k=1\),
we can therefore use, for \(0<v\le1/2\),
\[
 M_k(0)=\lim_{v\downarrow0}M_k(v),\qquad
 M_{k+1}(v)=\frac{M_k(v)-M_k(0)}{v}.
\]
The integrands are bounded by two, so the first equality follows by
dominated convergence. This determines all positive moments, and the
zeroth moment is one. Uniform polynomial approximation on \([0,1]\)
determines \(\sigma\) uniquely. Consequently the entire sequence of
compactified measures converges, since otherwise a subsequence outside a
neighborhood of \(\sigma\) would have a further subsequence converging to
\(\sigma\).

\smallskip\noindent\emph{Returning to the real line.}
Since \(z=1/(1+X)\) and \(y=X-4\), we recover the zero coordinate
as \(y=z^{-1}-5\) for \(z>0\). The map is continuous on \((0,1]\)
and \(\sigma(\{0\})=0\). For an open subset of
the real line, its inverse image with \(0\) removed is relatively open
and has the same limiting mass as the full inverse image. The open-set
criterion for weak convergence therefore gives weak convergence of
\(\nu_{D,j}\) to the image \(\nu\) of \(\sigma\). This is a probability
measure on \([-4,\infty)\), and the kernel identity gives its usual
Cauchy transform in \eqref{eq:cauchy}. Conversely, any probability
measure on that half-line satisfying the equation pushes forward under
\(u\mapsto1/(5+u)\) to a compactified solution. The preceding uniqueness
argument then identifies the original measure as well.

\smallskip\noindent\emph{Point masses.}
Fix \(a\in\mathbb R\) and let \(\eta\downarrow0\).
The kernel \(i\eta/(a+i\eta-u)\) has modulus at most one and tends
to the indicator of \(u=a\). Hence \(i\eta G(a+i\eta)\to w=\nu(\{a\})\).
For \(a\notin\{-4,0\}\), multiply \eqref{eq:cauchy} by \((i\eta)^3\) and
pass to the limit to obtain \(-a^2(a+4)^2 w^3=0\). At the two exceptional
points multiplication by \(i\eta\) gives, respectively,
\[
 -4w(2w+\rho)^2=0,\qquad 16w^2(3+\rho-w)=0 .
\]
In each case \(0\le w\le1\) implies \(w=0\). The two intervals in
Theorem~\ref{thm:roots} are now continuity sets in the \(y\)-coordinate.
Their masses \(j/D\) and \(1-j/D\) converge to the stated values. Together
with Theorem~\ref{thm:quantile} this proves the joint limit.
\end{proof}

\section{The density and the gap in the zero distribution}\label{sec:density}

Return to the original zero coordinate \(X=y+4\). Write \(\mu\) for
the translate by \(4\) of the limiting measure in Theorem~\ref{thm:measure}.
Put \(r=\rho\), \(\Lambda=\Lambda(r,\theta)\), \(L=L_r\) and \(H=H_r\).
The masses \(\theta\) and \(1-\theta\) on the two sides of \(4\) will
select the branch of an algebraic function. Define
\[
 G_X(z)=G(z-4),\qquad h(z)=z(z-4)G_X(z).
\]
Multiplication of \eqref{eq:cauchy} by \(-z(z-4)\) gives
\begin{equation}\label{eq:zero-cubic}
 P(z,h)=h^3-(3z+4r)h^2-(z-4)(r^2-3z)h-z(z-4)(z-\Lambda)=0 .
\end{equation}
Define the polynomial \(C\) of degree at most two by
\begin{align*}
 [z^2]C &= 27(H-\Lambda)^2,\\
 C(0)&=16r^3(2\Lambda+r^3+6r^2+12r),\\
 C(4)&=-256(\Lambda-4)(r+3)^3.
\end{align*}
For later use set \(c_r=4r^3/(27(r+2))\).

\begin{theorem}[Zero density and support]\label{thm:density}
The measure \(\mu\) is absolutely continuous. At \(x>0\) put
\(\Delta(x)=-x(x-4)C(x)\). Where \(\Delta(x)<0\), there is exactly
one root \(h_+(x)\) of \(P(x,\cdot)\) with positive imaginary part.
A density of \(\mu\) is
\begin{equation}\label{eq:density}
 f(x)=\frac{\operatorname{Im} h_+(x)}{\pi x|x-4|}
 \qquad (x>0,\ \Delta(x)<0)
\end{equation}
and \(f(x)=0\) elsewhere. The table gives the closed support of \(\mu\).
In the two rows with \(a<b\), these are the roots of \(C\).
At \(\Lambda=H\), \(a_H\) is the root of the linear polynomial \(C\).
\[
\begin{array}{lll}
 \text{Energy} & \text{Parameters or endpoints} & \operatorname{supp}\mu\\ \hline
 \Lambda=L & 0\le r\le6 & [4,\infty)\\
 \Lambda=L & r>6,\quad c_r>4 & [c_r,\infty)\\
 L<\Lambda<4 & 0\le a<b<4 & [a,b]\cup[4,\infty)\\
 L<\Lambda=4<H & c_r<4 & [c_r,\infty)\\
 4<\Lambda<H & 0\le a<4<b & [a,4]\cup[b,\infty)\\
 \Lambda=H & 0\le a_H<4 & [a_H,4]
\end{array}
\]
For \(0<\theta<1\) the support is connected exactly when
\(\theta=F_r(4)\). The value \(F_r(4)\) lies in \((0,1)\) for \(r<6\) and
equals zero for \(r\ge6\).
\end{theorem}

\begin{proof}
\emph{Upper boundary values.}
The Cauchy transform is continuous on the open upper half-plane by
dominated convergence. At each real \(x\), the values of \(h(z)\)
stay bounded as \(z\) approaches \(x\) from above. Otherwise one could
divide \eqref{eq:zero-cubic} by \(h^3\) along an unbounded subsequence
with \(|h|\to\infty\) and obtain \(1=0\).
All cluster values are roots of \(P(x,\cdot)\), a finite set.
If \(w\) is one such value, a circle of arbitrarily small positive
radius about \(w\) avoids all these roots. Its compactness then excludes
it from the image of a sufficiently small open upper half-disk about
\(x\). The image is connected and meets the inside of the circle, so it
lies wholly inside. This proves that \(h\) has a limit \(h_0(x)\).
Taking boundary limits at nearby real points in the same half-disk
estimate gives continuity of \(h_0\).

\smallskip\noindent\emph{Inversion.}
For \(\eta>0\), \(-\operatorname{Im}G_X(x+i\eta)/\pi\) is the integral
against \(\mu(du)\) of \(\eta/(\pi((x-u)^2+\eta^2))\). On a compact
interval \([p,q]\) avoiding \(0,4\), these averages are uniformly
bounded as \(\eta\downarrow0\) and tend pointwise to
\[
 f(x)=-\frac{\operatorname{Im}h_0(x)}{\pi x(x-4)} .
\]
Indeed any sequence of sample points has a convergent subsequence and
the preceding boundary limit holds along arbitrary approaches from
above. By Fubini the integral of the averages from \(p\) to \(q\) is
\[
 \frac1\pi\int\left(\arctan\frac{q-u}{\eta}
                    -\arctan\frac{p-u}{\eta}\right)d\mu(u).
\]
The integrand including \(1/\pi\) is bounded by one and tends to the
interval indicator away from the endpoints. Theorem~\ref{thm:measure}
excludes atoms there. Thus \(f\ge0\) recovers the interval masses.
Exhausting each open interval between the exceptional points and using
atomlessness at \(0,4\) proves \(\mu=f\,dx\) on the whole line. Set
\(f(0)=f(4)=0\). Continuity away from these two points and the support
bound of Theorem~\ref{thm:measure} give \(f=0\) on the negative axis.

\smallskip\noindent\emph{Possible cuts.}
We compute discriminants before specializing parameters. In particular,
for a quadratic expression \(Ax^2+Bx+C_0\) we use \(B^2-4AC_0\)
even when \(A=0\). Expansion gives
\begin{align}
 \operatorname{disc}_h P(x,h)&=-x(x-4)C(x),\label{eq:zero-discr}\\
 \operatorname{disc}_x C&=
 16(27\Lambda+r^3-9r^2)(3\Lambda+r^3+7r^2+16r)^3.\notag
\end{align}
In particular, the two roots are distinct for \(L<\Lambda<H\),
since \(L\ge r^2(9-r)/27\).
Expanding \(-[x]C\) gives \(108\Lambda^2\) plus terms with positive
coefficients in \(r,\Lambda\). Thus \([x]C<0\) there since \(\Lambda>L\ge0\),
and \(C(0)\ge0\) places both roots in \([0,\infty)\).
For \(\Lambda>4\), \(C(4)<0\) puts \(4\) between them.
For \(\Lambda<4\), we have \(r<6\) and \(C(4)>0\).
Here \(C'(4)>0\), as can be checked from
\[
\begin{aligned}
 C'(4)={}&4(r+2)^3(6-r)(r+3)^2\\
 &+(4-\Lambda)\bigl[432(r^2+4r)+108(4-\Lambda)+2592\\
 &\hspace{41mm}+72r^3+360r^2+864r\bigr].
\end{aligned}
\]
Thus both roots lie below \(4\). At the special energies one obtains
\[
\begin{aligned}
 C(x)\big|_{\Lambda=4}
   &=(r+2)^3(x-4)(27(r+2)x-4r^3),\\
 C(x)\big|_{\Lambda=r^2(9-r)/27}
   &=\frac{\bigl((r+6)^3x-20r^3-72r^2\bigr)^2}{27}.
\end{aligned}
\]
In the first line \(c_r-4\) has the sign of \(r-6\). In the second
the squared factor has no zero above \(4\) for \(r\le6\), since its
value before squaring at \(4\) is \(16(6-r)(r+3)^2\).
At \(H\) the polynomial is linear with \(C(0)\ge0>C(4)\).
Consequently \(\Delta<0\) describes at most one open interval on
each side of \(4\) in the positive half-line.

\smallskip\noindent\emph{Branch selection.}
Write \(h_0(x)=u+iv\) and \(P(x,h)=h^3-Ah^2-Bh-E\). Its imaginary
part gives \(vR=0\) with \(R=3u^2-v^2-2Au-B\).
When \(R=0\), its real part gives \(E=(A-2u)(u^2+v^2)\), and hence
\[
 \Delta=-4v^2\bigl((3u-A)^2+v^2\bigr)^2 .
\]
In particular \(f>0\) requires \(\Delta<0\). On each candidate interval
the closed sets \(v=0\) and \(R=0\) are disjoint and cover the interval.
Thus \(f\) is either zero throughout or positive throughout.
The two masses from Theorem~\ref{thm:measure} force positivity on both
intervals for interior ranks. At the lower and upper ranks there is
only the right and the left interval, respectively, each of mass one.
When \(v\ne0\), the roots are \(u\pm iv,A-2u\), which proves
\eqref{eq:density}. Taking closures gives the table. Finally the
strict increase of \(F_r\) on \([L,H]\) gives the asserted critical rank.
\end{proof}

\begin{corollary}[Density near \(4\)]\label{cor:zero-four}
If \(\Lambda\ne4\), then as \(x\to4\) with
\((x-4)(\Lambda-4)<0\),
\[
 \sqrt{|x-4|}\,f(x)\longrightarrow
 \frac{\sqrt{|\Lambda-4|}}{4\pi\sqrt{r+3}} .
\]
If \(\Lambda=4\) and \(r<6\), the limit of \(f(x)\) from either side is
\(\sqrt{(6-r)(r+2)^3}/(32\pi(r+3))\).
At \(r=6,\ \theta=0\),
\[
 \lim_{x\downarrow4}\frac{f(x)}{\sqrt{x-4}}
 =\frac{1}{9\sqrt3\,\pi}.
\]
\end{corollary}
\begin{proof}
With \(h_0=u+iv\) as above put \(D_0=(3u-3x-4r)^2+v^2\).
The residue calculation in Theorem~\ref{thm:measure} gives \(h_0(4)=0\).
Hence \(D_0\to16(r+3)^2\).
At every point with \(f(x)>0\) the discriminant identity gives
\[
 4\pi^2xD_0^2(x-4) f(x)^2=C(x).
\]
In the first case \(C(4)\ne0\), so the stated side has positive
density near \(4\), and substitution gives the limit.
In the other two cases use the factorization of \(C\) at
\(\Lambda=4\). After cancellation of \(x-4\), the remaining factor at
\(4\) is \(4(r+2)^3(6-r)(r+3)^2\). At \(r=6\) one has
\(C(x)=27\cdot8^4(x-4)^2\), giving the last limit.
\end{proof}

\begin{corollary}[Tail and moment threshold]\label{cor:zero-tail}
For \(\theta<1\), put
\(K=\sqrt{3}\,(H-\Lambda)^{1/3}/(2\pi)\). Then
\begin{equation}\label{eq:zero-tail}
 f(x)\sim Kx^{-4/3},\qquad
 \mu([x,\infty))\sim 3Kx^{-1/3}\qquad (x\to\infty).
\end{equation}
For any rank and \(p\ge0\), the moment \(\int x^p\,d\mu(x)\) is
finite exactly when \(\theta=1\) or \(p<1/3\).
\end{corollary}
\begin{proof}
The upper rank has compact support. Otherwise \(H-\Lambda>0\)
and \(f\) is positive for all sufficiently large \(x\).
Put \(x=s^3\) and \(h_0(x)=x+s^2v\) in \eqref{eq:zero-cubic}.
Division by \(s^6\) gives \(v^3-Av^2-Bv-E=0\), with
\[
 A=\frac{4r}{s^2},\quad
 B=\frac{(r+2)(r+6)}{s}-\frac{4r^2}{s^4},\quad
 E=H-\Lambda-\frac{4(r^2-\Lambda)}{s^3}.
\]
The roots stay bounded. Since \(v\) belongs to the nonreal pair,
any cluster value \(u+iw\) satisfies
\(3u^2-w^2=0\) and \(H-\Lambda=-2u(u^2+w^2)\) by the coefficient
identities in the proof of Theorem~\ref{thm:density}.
Thus \(|w|=\sqrt3\,(H-\Lambda)^{1/3}/2\), proving the first
equivalence in \eqref{eq:zero-tail}. Integrating the bounds
\((K\pm\varepsilon)x^{-4/3}\) on a sufficiently distant half-line
gives the second. The moment test reduces to integrability of
\(x^{p-4/3}\) at infinity.
\end{proof}

\section{The same curve and the spectral bands}\label{sec:dual}

The cubic also recovers the local Jacobi bands. Put
\(s=(z-4)G_X(z)\), so \(P(z,zs)=-zQ(s,z)\), where
\[
 Q(s,z)=(1-s)^3z^2+M(s)z+4\Lambda-4r^2s,\qquad
 M(s)=4rs^2+(r^2+12)s-4-\Lambda .
\]
Here \(s\) is an algebraic coordinate. Its real interval \([0,1]\)
enters when we compare the discriminant with the Jacobi symbol.

\begin{proposition}\label{prop:dual}
The quadratic discriminant \(J_\Lambda(s)\) of \(Q\) in \(z\) has degree at most
three in \(s\). On \(0\le s\le1\),
\begin{equation}\label{eq:dual}
 J_\Lambda(s)=(b(r,s)-\Lambda)^2-4a(r,s)^2.
\end{equation}
For \(L<\Lambda<H\) and \(\Lambda\ne4\) the curve \(Q=0\) has an
elliptic model.
\end{proposition}

\begin{proof}
Expand \(M^2-16(1-s)^3(\Lambda-r^2s)\) to get \eqref{eq:dual}.
The leading cubic coefficient is \(A=8(2\Lambda+r^3+6r^2+12r)\).
A second discriminant calculation gives
\[
 \operatorname{disc}_s J_\Lambda
 =256(\Lambda-4)^2(27\Lambda+r^3-9r^2)(H-\Lambda)^3 .
\]
For \(s\ne1\) the change \(w=2(1-s)^3z+M(s)\) is invertible and
gives \(w^2=J_\Lambda(s)\). Write \(J_\Lambda=As^3+Bs^2+Cs+E\).
In the stated range \(A>0\), and \(U=As,\ V=Aw\) give the
Weierstrass equation
\[
 V^2=U^3+BU^2+ACU+A^2E .
\]
Its discriminant is \(16A^2\operatorname{disc}_s J_\Lambda\ne0\).
\end{proof}

Algebraic degeneration alone does not identify a spectral edge.
For example, when \(r>6\) the value \(r^2(9-r)/27\) lies strictly below
\(L=4\), since \(108-r^2(9-r)=(r-6)^2(r+3)\).

\begin{corollary}\label{cor:spectral-density}
The spectral distribution has density
\[
 p_r(\lambda)=\frac1\pi\int_{\{0<s<1:\ J_\lambda(s)<0\}}
      \frac{ds}{\sqrt{-J_\lambda(s)}} .
\]
In particular, \(F_r(\lambda)=\int_{-\infty}^\lambda p_r(t)\,dt\)
for all \(\lambda\), and \(F_r'=p_r\) almost everywhere.
\end{corollary}
\begin{proof}
For fixed \(0<s<1\), the map \(u\mapsto t=b+2a\cos u\)
decreases strictly from \(b+2a\) to \(b-2a\) as \(u\) runs from
\(0\) to \(\pi\). Its absolute derivative is
\(2a\sin u=\sqrt{-J_t(s)}\).
Changing variables gives the indicated kernel on the open band,
with integral \(\pi\) before normalization. Thus the kernel is
integrable on the product space. Integrating first in \(s\) proves
the formula for \(F_r\), and Lebesgue differentiation gives the
derivative. Values of the density on the null set where the
displayed integral diverges may be chosen arbitrarily.
\end{proof}

\section{The critical spectral distribution}\label{sec:critical}

The lower spectral edge changes formula at \(r=6\). We study the
limiting distribution function in a neighborhood of that transition.
In the following integral formulas \(\arccos\) is extended by \(0\)
above \(1\) and by \(\pi\) below \(-1\). For \(0<s<1\) set
\[
 W_r(s,\lambda)=\arccos\frac{b(r,s)-\lambda}{2a(r,s)}.
\]
At fixed \(s\), the angles in \((0,\pi)\) with \(B_r(s,u)\le\lambda\)
form an interval of length \(W_r(s,\lambda)\), since cosine is
decreasing. Thus
\begin{equation}\label{eq:angle-width}
 F_r(\lambda)=\frac{1}{\pi}\int_0^1 W_r(s,\lambda)\,ds .
\end{equation}

\begin{theorem}[Critical scaling]\label{thm:critical-scaling}
Let \(\varepsilon\downarrow0\), \(r=6+\varepsilon k\), and let
\(k=k(\varepsilon)\to\kappa\in\mathbb R\).
For every fixed \(z\in\mathbb R\),
\begin{equation}\label{eq:critical-scaling}
 \frac{F_r(4+\varepsilon^2z)}{\varepsilon^{3/2}}
 \longrightarrow
 \frac{1}{\pi}\int_0^\infty
 \sqrt{\frac{[z-\tfrac{32}3\kappa x-\tfrac{256}3x^2]_+}{12x}}\,dx ,
\end{equation}
where \([y]_+=\max(y,0)\).
In particular, as \(\delta,\theta\downarrow0\),
\[
 F_6(4+\delta)\sim C_*\delta^{3/4},\qquad
 \Lambda(6,\theta)-4\sim(\theta/C_*)^{4/3},
 \qquad
 C_*=\frac{\sqrt{\sqrt3/16}}{2\pi\sqrt{12}}
       \mathrm B\!\left(\tfrac14,\tfrac32\right).
\]
\end{theorem}

\begin{proof}
Write \(A=4\sqrt{(1-s)^3(3+r-s)}\) and
\(E=r^2-12+(24+4r)s-8s^2\), so that \(a=sA\) and \(b=4+sE\).
For \(5\le r\le7\), \(0\le s\le1\), we have \(13\le E\le89\)
and \(0\le A\le16\). Rationalizing the lower band gives
\[
 E-2A=(r+8s-6)M,\qquad M=\frac{(r+2)^3}{E+2A},\qquad 1\le M\le60.
\]
Here \(A\ge1\) if \(s\le1/2\).
With \(s=\varepsilon x\) and \(\lambda=4+\varepsilon^2z\), we obtain
\[
 W_r(s,\lambda)=\arccos(1-\varepsilon R),\qquad
 R=\frac{z-x(k+8x)M}{2xA}.
\]
For fixed \(x>0\), \(A\to12\) and \(M\to32/3\).
If \(R\to R_0\), the angular width divided by \(\sqrt\varepsilon\)
tends to \(\sqrt{[2R_0]_+}\). Indeed, with \(w=\arccos(1-\varepsilon R)\),
one has \(2\sin(w/2)=\sqrt{[2\varepsilon R]_+}\) for all sufficiently
small \(\varepsilon\), and \(\sin(w/2)/(w/2)\) extends continuously by
one at zero.

Take \(K=\max(1,z,1-\kappa)\), so eventually \(k\ge-K\) and
\(\varepsilon K<1/2\). For \(x\ge K\) with \(s<1\) the numerator of
\(R\) is nonpositive, giving width zero. For \(0<x<K\),
\(2R\le(K+60K^2)/x\). The bound
\(\arccos y\le(\pi/2)\sqrt{[2(1-y)]_+}\) follows from
\(2v/\pi\le\sin v\) for \(0\le v\le\pi/2\).
Thus a constant times \(x^{-1/2}\) dominates the scaled width on
\((0,K)\). Substitution in \eqref{eq:angle-width} and dominated
convergence give \eqref{eq:critical-scaling}.

At \(k=0,\ z=1\) take \(\varepsilon=\sqrt\delta\).
The integral is positive, and \(x=(\sqrt3/16)\sqrt u\) reduces it to
the stated constant with
\(\mathrm B(1/4,3/2)=\int_0^1u^{-3/4}\sqrt{1-u}\,du\).
By strict increase, \(\Lambda(6,\theta)-4\) approaches zero from above.
Taking this difference for \(\delta\) and using \(F_6(\Lambda)=\theta\)
gives the inverse asymptotic.
\end{proof}

These conclusions concern the limiting law. They do not estimate
the error of a finite-degree eigenvalue at a fixed rank.

\subsection{The rank at which the gap closes}

For \(0\le r<6\) write \(d=r+2\) and
\(K(z)=(z^2-4z-8)/(8\sqrt{z+1})\). The critical rank of
Theorem~\ref{thm:density} is
\begin{equation}\label{eq:critical-rank}
 \theta_c(r)=F_r(4)=
 \frac{1}{\pi}\left[\arccos K(d)
       -d\arctan\left(\frac13\sqrt{\frac{8-d}{d}}\right)\right].
\end{equation}
In particular, \(\theta_c(0)=1/2\) and
\(\theta_c(r)\sim \sqrt2\,(6-r)^{3/2}/(18\pi)\) as \(r\uparrow6\).

Indeed, put \(z=d/(1-s)\), \(V(z)=\sqrt{(8-z)/z}\) for \(0<z\le8\),
and \(T(z)=\arccos K(z)\).
Then \(W_r(s,4)=T(z)\), which vanishes for \(z\ge8\).
For \(0<z<8\), the identity
\(1-K(z)^2=z^3(8-z)/(64(z+1))\) gives
\[
 T'(z)=\frac{-3}{2V(z)(z+1)},\qquad
 \frac{d}{dz}\arctan(V(z)/3)=\frac{T'(z)}z.
\]
Thus \((s-1)T(z)+d\arctan(V(z)/3)\) is a primitive of \(T(z)\) in
\(s\) up to \(s=1-d/8\), where it vanishes. This proves
\eqref{eq:critical-rank} by \eqref{eq:angle-width}. At \(d=2\)
the two angles are \(5\pi/6\) and \(\pi/6\).
For the asymptotic take \(\kappa=k=-1\) and \(z=0\) in
\eqref{eq:critical-scaling}. The integrand on the right is
\((2\sqrt2/3)\sqrt{1-8x}\) up to \(x=1/8\) and zero thereafter,
giving the stated coefficient.

\section{Fixed rank at the transition}\label{sec:quartic}

The polynomial \(V(x)=(256x^2+32\kappa x)/3\) in the integrand of
\eqref{eq:critical-scaling} reappears as a potential. We return to
finite degree and now use \(z\) for the rescaled zero coordinate
\(D^{2/3}(4-X)/12\). Fix \(j\ge0\) and \(\alpha>0\). As in
Section~\ref{sec:sharp}, take
\[
 e=\alpha-\tfrac12,\qquad t=4e(e-1).
\]
For real \(e\), the correction \(-16ke(e-1)\) to \(c_k\) from
Section~\ref{sec:bands} cancels \(4tk\), giving
\[
 c_{k+1}=16(k+1)(k+\alpha)(3D+m+\alpha+\tfrac12-k).
\]
For all sufficiently large \(D\ge\max(1,j)\) let \(f_{D,j}\) be the monic eigenpolynomial
of rank \(j\). Put
\[
 h=D^{-1/3},\qquad m=6D+\kappa_D/h.
\]
We assume \(\kappa_D\to\kappa\in\mathbb R\), so \(m>-1\) for large \(D\).

\begin{theorem}[Fixed-rank limit]\label{thm:quartic}
There is exactly one real \(E=E_j(\alpha,\kappa)\) and entire
function \(U\), real on the real axis, satisfying
\begin{equation}\label{eq:level}
 12(zU''+\alpha U')=(V(z)-E)U,\qquad
 U(0)=1,\qquad\lim_{x\to+\infty}U(x)=0
\end{equation}
with precisely \(j\) positive zeros. The energies increase strictly
with \(j\) and exhaust the real energies of \eqref{eq:level} under
the prescribed regularity and reality conditions.
The function \(U\) belongs to the Laguerre--P\'olya class.
Its zeros are all real and simple, and infinitely many are negative.
Moreover
\begin{align}
 E_D&=h^5(\lambda_j-4D^3+12\alpha D^2)\longrightarrow E,
 \label{eq:energy-scale}\\
 F_D(z)&=\exp(-z/h)\frac{f_{D,j}(4-12h^2z)}{f_{D,j}(4)}
 \longrightarrow U(z)\label{eq:profile-scale}
\end{align}
locally uniformly in the complex variable in the second line.
\end{theorem}

\begin{proof}
We first bound \(E_D\) from below and control the largest positive
zero of \(F_D\) whenever \(E_D\) is bounded above. We use the dilation
\(w=1\) for the desired limit. If \(E_D\to+\infty\) along a subsequence,
taking \(w=1/E_D\) keeps \(wE_D=1\) and removes the potential from the
limiting equation, producing too many positive zeros.

\smallskip\noindent\emph{Exact equation.}
The barrier below uses the signs of the two highest derivative
coefficients and a lower bound for \(P\). The first two Taylor
equations at zero then give local bounds.
Suppress the index $D$ on the polynomial and write $k=\kappa_D$. Define
\begin{align*}
c&=-2\alpha h(2\alpha h+2k+h)/3,\\
b&=32k/3+(36\alpha+92/3)h+k^2h^2+(4\alpha+3)kh^3+(4\alpha^2+2\alpha-2)h^4,\\
P(x)&=c+bx+x^2[256/3+4kh^2-50h^3+12h^6
           +(-44+36h^3)h^2x+12h^4x^2],\\
d&=-12\alpha+hc,\qquad v=-12-4kh^2/3+2h^3/3,\\
l&=28kh/3+(36\alpha+94/3)h^2+k^2h^3+(4\alpha+3)kh^4+(4\alpha^2+2\alpha-2)h^5,\\
B(x)&=d+lx+x^2(136h+8kh^3-64h^4+12h^7)
            +x^3(-96h^3+72h^6)+36h^5x^4 .
\end{align*}
For $w>0$ put $s=h^2wz$. Then $G(z)=F_D(wz)$ satisfies
\[
 \tfrac43 h^3z^2(1-3s)^2 G^{(3)} +
 z(1-3s)[v+(16-12h^3)s-12s^2]G''+
 B(wz)G'+w(P(wz)-E_D)G=0.
\]
Indeed substitute $X=4-12h^2wz$ and
$\partial_X=-(\partial_z+w/h)/(12h^2w)$ into the eigenvalue equation,
then multiply by $wh^5$.
As \(w\to w_0\) and \(wE_D\to L\), the coefficients of \(G^{(3)},G'',G'\)
tend to \(0,-12z,-12\alpha\). Thus any locally uniform subsequential
limit \(U\) of \(G\) satisfies
\[
 12(zU''+\alpha U')=[w_0 V(w_0z)-L]U,\qquad
 V(x)=(256x^2+32\kappa x)/3 .
\]

\smallskip\noindent\emph{Barrier.}
Take $w=1$. On $0\le x\le A=1/(3h^2)$ the coefficient of $G''$ is nonpositive
for all sufficiently small $h$, since $-v>9$ and $s\le1/3$.
The coefficient of $G^{(3)}$ is nonnegative. The bracket in $P$ is at least
$70-44/3>50$, so $P(x)\ge c-b^2+x^2$.
Let $\xi_i=(4-r_i)/(12h^2)$ for the roots $r_i$ in $X$.
Beyond the last zero use
\[
 H(x)=G'(x)/G(x)=-1/h+\sum_i(x-\xi_i)^{-1}.
\]
Suppose $E_D\le R$ for a fixed real $R$. At $A$, the identity at $X=0$
gives $H(A)=-1/h+3h^2\lambda_j/[(m+1)(m+2)]<0$ for all sufficiently large $D$,
since $3(4-12\alpha h^3+Rh^4)<(6+kh^2+h^3)(6+kh^2+2h^3)$.
Whenever $x\in[0,A]$ lies beyond every zero and $H(x)\ge0$,
there is a $y\in[x,A]$ with $H(y)=0$. There
\[
 G''/G=-\sum_i(y-\xi_i)^{-2}\le0,\qquad
 G^{(3)}/G=2\sum_i(y-\xi_i)^{-3}\ge0.
\]
The equation gives $E_D\ge P(y)\ge c-b^2+x^2$.
If there is a positive zero, take $x$ just beyond the last one, where $H>0$.
If there is none, take $x=0$ when $H(0)\ge0$.
Otherwise $E_D=c+dH(0)\ge c$ as $d<0$.
Taking $R=0$ gives $E_D\ge\min\{0,c-b^2\}$ for all sufficiently large $D$.
On any subsequence bounded above, all positive zeros remain bounded, and for
every sufficiently large fixed $x$, $F_D(x)F_D'(x)\le0$ eventually.

\smallskip\noindent\emph{Normality.}
For $w\to w_0$ and $wE_D\to L$ finite, the first two rows are
\[
 dG'(0)=wE_D-wc,\quad (v+d)G''(0)+w(l+c-E_D)G'(0)+w^2b=0.
\]
They bound both derivatives since $d\to-12\alpha$, $v+d\to-12(1+\alpha)$.
Write $G(z)=\exp(-wz/h)\prod_i(1+\beta_i z)$ with $\beta_i$ real.
Then $\sum_i\beta_i^2=G'(0)^2-G''(0)$. Applying
$|1+\beta z|\le\exp(\beta\Re z+\beta^2|z|^2/2)$ to each factor gives
\[
 |G(z)|\le\exp(G'(0)\Re z+\tfrac12 |z|^2\sum_i\beta_i^2).
\]
Cauchy's bound on unit circles and Arzel\`a--Ascoli now yield a locally uniformly
convergent subsequence. All derivatives converge locally uniformly.
Its limit $U$ is entire, real on the real axis, $U(0)=1$, and solves the
limiting equation. For each fixed real $x$, $|G(x+iy)|$ is nondecreasing in
$|y|$, hence so is $|U(x+iy)|$. A nonreal zero would force a segment of zeros.
Write $Q=[w_0V(w_0z)-L]/12$. Differentiating $zU''+\alpha U'=QU$ gives
\[
 zU^{(n+2)}+(\alpha+n)U^{(n+1)}=(QU)^{(n)}.
\]
These rows give uniqueness from $U(0)$ and simplicity of all zeros by Taylor expansion.
The limit has at most $j$ positive zeros, since signs persist on disjoint
intervals about any finite collection of simple zeros.

\smallskip\noindent\emph{Upper bound and oscillation.}
A real solution of $12(xY''+\alpha Y')=C(x)Y$ with $C\le-1$ eventually
has arbitrarily large zeros. Indeed, on a zero-free tail,
$g=xY'/Y$ satisfies $xg'\le (1-\alpha)g-g^2-x/12$.
For large $x$ this implies both $g'\le-1/24$ and $xg'\le-g^2/2$.
Eventually $g<-8$, but on $[R,2R]$ one has $(1/g)'\ge1/(4R)$, a contradiction.
If $E_D\to+\infty$ along a subsequence, use $w=1/E_D$.
The limiting equation then has $C=-1$, contradicting the bound of $j$ positive
zeros. This proves boundedness. Return to $w=1$. The same argument for
$Y(x)=U(-x)$, with $C(x)=L-V(-x)$, gives infinitely many negative zeros.
By the barrier, we can pass to a further subsequence along which all $j$
positive zeros converge. None tends to zero since $U(0)=1$, and coalescence
would yield a double zero by Rolle's theorem and convergence of the derivatives.
Thus the limit has exactly $j$ positive zeros.

\smallskip\noindent\emph{Boundary selection.}
Every such limit obeys $UU'\le0$ eventually by the barrier.
For large $x$ one has $V-L\ge12x$, so $(UU')'\ge U^2$.
As $U^2$ is nonincreasing there, $(x-R)U(x)^2\le-U(R)U'(R)$ for large $R<x$.
Also $(x^\alpha U')^2$ is nonincreasing there by the equation.
Thus $U\to0$ and $x^\alpha U'$ is bounded.

\smallskip\noindent\emph{Nodal comparison.}
Consider any two solutions $U,W$ of \eqref{eq:level} with energies
$L<M$. The same flux bound holds
for any normalized real entire solution with decay, even before
counting zeros. Indeed, on the tail,
\[
 (x^\alpha U U')'=x^\alpha (U')^2+
 x^{\alpha-1}(V-L)U^2/12\ge0 .
\]
If $UU'>0$ there at any point, then $U^2$ would be strictly increasing
from that point on, contrary to decay. Thus $UU'\le0$, as required.
No zero can occur far out, since $U^2$ would then vanish on a
half-line. Compact sets contain only finitely many zeros, so every
such solution has a finite node count.
For the two solutions we have
\[
 [x^\alpha(U'W-UW')]'=\tfrac{M-L}{12}x^{\alpha-1}UW.
\]
If $W$ has no zero on a nodal interval of $U$, change a sign to make $UW>0$.
The bracket is strictly increasing there. At finite nodal endpoints its
values are nonnegative on the left and nonpositive on the right, as follows
by differentiating $UW$ from the interior. Its limits at zero and infinity
vanish by regularity and the preceding bounds. Thus $W$ has at least one zero
in each nodal interval of $U$ on $(0,\infty)$ and hence more positive zeros
than $U$. Equal energies give identical solutions by Taylor uniqueness. This proves
both uniqueness at fixed $j$ and the asserted ordering. Each subsequence
of degrees has a further subsequence converging to a pair with these
properties, so the pair exists and the full sequence converges.
This applies to every \(j\) and every \(\kappa\), for instance along
\(\kappa_D=\kappa\) after omitting finitely many degrees.

To see the Laguerre--P\'olya assertion, replace the exponential in
\(F_D\), for fixed \(D\), by \((1-z/(nh))^n\). The resulting
polynomials have only real zeros. These exponential approximants
are bounded by \(\exp(|z|/h)\) and converge pointwise to
\(\exp(-z/h)\). By the same normality argument a subsequence
converges locally uniformly. Thus \(F_D\) lies in the closure of
the real-rooted polynomials for uniform convergence on compact
sets. So does \(U\).
\end{proof}

\begin{corollary}[Complementary parameters]\label{cor:interlace}
For \(0<\alpha<1\),
\[
 E_j(\alpha,\kappa)<E_j(2-\alpha,\kappa)<E_{j+1}(\alpha,\kappa).
\]
\end{corollary}

\begin{proof}
All the decaying solutions just obtained satisfy
\(\lvert U(x)\rvert\le C\exp(-x)\) for large \(x\).
Indeed \(K=UU'+U^2\) has derivative at least \((U'+U)^2\) there,
since \(V-E\ge12x\) and \(UU'\le0\). Also \(K\le U^2\to0\).
Thus \(K\le0\), so \(\exp(2x)U^2\) is eventually nonincreasing.

Take two solutions \(f,g\) with parameters \(a,d\) in either order,
\(a+d=2\), and energies \(L,M\), respectively. Then
\[
 W=x(f'g-fg')+(a-1)fg,\qquad W'=(M-L)fg/12.
\]
The flux bounds and exponential decay give \(W(\infty)=0\),
whereas \(W(0)=a-1\ne0\). Thus the energies differ.

Suppose \(L<M\). On every nodal interval of \(f\) starting at
a positive zero, the argument of Theorem~\ref{thm:quartic}
applies to \(W\). The added product vanishes at finite nodal
endpoints. Hence \(g\) has a zero in each such interval, including
the unbounded one. If \(a>1\), the same holds in the first interval
starting at \(0\), since \(fg>0\) near zero and \(W(0)>0\).
At equal node counts, the lower energy must therefore have
\(a=\alpha\). A solution with \(j+1\) positive zeros cannot be
lower in energy than one with \(j\) positive zeros for the
complementary parameter. This gives both inequalities.
\end{proof}

\section{The quartic oscillator and the zeros near 4}\label{sec:sector}

We now recover the two parities of the original finite problem.
For any \(\alpha>0\), the solution of Theorem~\ref{thm:quartic}
satisfies \(x^\alpha U'(x)\to0\) as \(x\downarrow0\) by regularity.
The even entire function \(W(q)=U(q^2)\) satisfies, for \(q\ne0\),
\[
 -3\left(W''+\frac{2\alpha-1}{q}W'\right)+V(q^2)W=E W.
\]
Indeed \(W'=2qU'(q^2)\) and \(W''=2U'(q^2)+4q^2U''(q^2)\).
On \(q>0\) the substitution \(Y=q^{\alpha-1/2}W\) gives
\[
 -3Y''+\left(V(q^2)+\frac{3(\alpha-1/2)(\alpha-3/2)}{q^2}\right)Y
 =E Y
\]
by differentiating the power twice. We impose regularity on \(U\).
The extra power in \(Y\) need not be integral.

\begin{corollary}[Even and odd sectors]\label{cor:sector}
Take \(t=0\) and fix \(e\in\{0,1\}\). For the levels and solutions of
Theorem~\ref{thm:quartic} with \(\alpha=e+1/2\) write
\[
 \mathcal E_{2j+e}=E_j(e+1/2,\kappa),\qquad
 \psi_{2j+e}(q)=q^e U(q^2).
\]
These energies are strictly increasing in \(2j+e\).
The functions are even for \(e=0\), odd for \(e=1\), and decay
at both ends of the real axis. They are square integrable there
and satisfy
\begin{equation}\label{eq:oscillator}
 -3\psi''+\left(\frac{256}{3}q^4+\frac{32}{3}\kappa q^2\right)\psi
   =\mathcal E_{2j+e}\psi ,
 \qquad \psi^{(e)}(0)=1 .
\end{equation}
All their zeros lie on the real and imaginary axes.
There are \(j\) positive real zeros and infinitely many zeros on the
positive imaginary axis. For \(m=6D+\kappa_D D^{1/3}\),
\(\kappa_D\to\kappa\),
\begin{align}
 \lambda_j&=4D^3-(6+12e)D^2+
 D^{5/3}\bigl(\mathcal E_{2j+e}+o(1)\bigr),\label{eq:even-odd}\\
 q^e\exp(-D^{1/3}q^2)
 \frac{f_{D,j}(4-12D^{-2/3}q^2)}{f_{D,j}(4)}
 &\longrightarrow\psi_{2j+e}(q)\label{eq:osc-profile}
\end{align}
with locally uniform convergence on \(\mathbb C\) in the second line.
For fixed \(e\), the gap \((\lambda_{j+1}-\lambda_j)/D^{5/3}\)
tends to \(\mathcal E_{2j+2+e}-\mathcal E_{2j+e}\).
\end{corollary}

\begin{proof}
Corollary~\ref{cor:interlace} gives the ordering. The exponential
bound in its proof extends to \(x\ge0\) by enlarging the constant.
Thus \(|\psi(q)|^2\le C^2q^{2e}\exp(-2q^2)\) on the real axis,
giving decay and square integrability in both sectors.
The inverse-square term vanishes, so \eqref{eq:oscillator} follows,
including at \(q=0\) by continuity. The initial conditions follow
from \(U(0)=1\). Squaring \(q\) sends each axis to a real half-line,
so the zero assertions follow from Theorem~\ref{thm:quartic}.
The two limits are \eqref{eq:energy-scale} and
\eqref{eq:profile-scale} at the specified \(\alpha\), since squaring
maps compact sets to compact sets. Subtraction gives the gap limit.
\end{proof}

\begin{corollary}[Individual zeros]\label{cor:tracking}
In the setting of Theorem~\ref{thm:quartic}, order the zeros of
\(f_{D,j}\) on each side by increasing distance to \(4\),
\[
 4>r^-_{D,1}>\cdots>r^-_{D,j},\qquad
 4<r^+_{D,1}<\cdots<r^+_{D,D-j}.
\]
Write \(0<x_1<\cdots<x_j\) for the positive zeros of \(U\) and
\(-y_1,-y_2,\ldots\), with \(0<y_1<y_2<\cdots\), for its negative
zeros. Then
\[
 \frac{D^{2/3}}{12}(4-r^-_{D,\ell})\longrightarrow x_\ell
 \quad(1\le\ell\le j),\qquad
 \frac{D^{2/3}}{12}(r^+_{D,\ell}-4)\longrightarrow y_\ell
 \quad(\ell\ge1\ \text{fixed}).
\]
For \(\alpha=e+1/2\), \(e=0,1\), the corresponding positive real and
positive imaginary zeros of \(\psi_{2j+e}\) are \(\sqrt{x_\ell}\)
and \(i\sqrt{y_\ell}\), respectively.
\end{corollary}

\begin{proof}
For the positive zeros choose \(R\) larger than the last one, or any
\(R>0\) if \(j=0\). For the negative zeros work with \(U(-x)\)
and choose \(R\) past the required zeros with \(U(-R)\ne0\).
In either case each simple zero in \([0,R]\) has arbitrarily small
isolating intervals on which the endpoint signs are opposite.
These signs persist for \(F_D(x)\) or \(F_D(-x)\), respectively.
There cannot be extra zeros along any subsequence. Otherwise,
compactness and uniform convergence would give a further limit zero,
or two zeros converging to one, impossible by Rolle's theorem and
convergence of derivatives. Thus the lists in each interval have the
same length eventually, and their entries converge in order.
The change of variable in \eqref{eq:profile-scale} gives the two
scalings, and squaring \(q\) gives the last assertion.
\end{proof}

At fixed \(j\), the \(j\) zeros to the left of \(4\) contribute
vanishing mass to the measure of Theorem~\ref{thm:measure}.
The last corollary locates all of them at the transition.
On the other side, a fixed number of zeros near \(4\) is visible
in the same coordinates, even though the limiting zero distribution
at \(\theta=0\) has the unbounded tail of
Corollary~\ref{cor:zero-tail}.

\section*{Formal verification}
The project repository is
\url{https://github.com/ixixi/polynomial-eigenfunction-zeros}.
The accompanying Lean source archive matches this manuscript and uses Lean 4.35.0 and mathlib at revision
\texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}.
From the extracted directory run \texttt{lake exe cache get},
\texttt{lake build} and \texttt{lake env lean checks/Verify.lean}.
All declarations below are in the namespace
\texttt{PolynomialEigenfunctionZeros}, with the last group in its
subnamespace \texttt{Quartic}. The proofs use only the
standard axioms of propositional extensionality, classical choice
and quotient soundness. The numerical diagrams are illustrative.

We also formalize the applications of the cited common-sign, mesh,
varying-recurrence and finite-band theorems as implications from
their general statements. All conclusions for our polynomials have
independent proofs in Lean. In particular, the quantitative root
ratio bound follows there by polar differentiation.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
Result & Principal Lean declarations\\
\hline
Theorems~\ref{thm:finite}, \ref{thm:roots}
 & \texttt{ordered\_eigenpairs}, \texttt{ordered\_locations}\\
Remark~\ref{rem:preserver} & \texttt{fails\_preservation}, \texttt{fails\_on\_quadratics}\\
Section~\ref{sec:matrix} & \texttt{opposite\_signs}, \texttt{euler\_factorization}\\
Lemma~\ref{lem:test}, Theorem~\ref{thm:collision}
 & \texttt{double\_root\_criterion\_splits}, \texttt{no\_collision}\\
Lemma~\ref{lem:multiplier}, Theorem~\ref{thm:profiles}
 & \texttt{multiplier\_simple}, \texttt{both\_limits}\\
 & \texttt{multiplier\_mesh}, \texttt{series\_limits}\\
Theorem~\ref{thm:sharp}
 & \texttt{fiveFull\_spectrum}, \texttt{fiveSharp}\\
Equation~\eqref{eq:sharp} & \texttt{deformation\_sharp}, \texttt{extended\_spectrum}\\
Lemma~\ref{lem:scaling}, Theorem~\ref{thm:bands}
 & \texttt{jacobi\_shift\_limit}, \texttt{band\_bounds}\\
Theorem~\ref{thm:weak}
 & \texttt{no\_outliers}, \texttt{moments}, \texttt{spectral\_weak}\\
Equation~\eqref{eq:walk}, Remark~\ref{rem:arrays}
 & \texttt{uniform\_propagation}, \texttt{array\_limits}, \texttt{band\_constant}\\
Theorem~\ref{thm:quantile}
 & \texttt{spectral\_quantile}, \texttt{spectral\_edges}\\
Theorem~\ref{thm:measure}
 & \texttt{spectral\_and\_zero\_limit}, \texttt{branch\_right\_limit}\\
 & \texttt{momentTransform\_quotient}, \texttt{vertical\_residue\_limit}\\
Theorem~\ref{thm:density} & \texttt{zeroXLaw\_density}, \texttt{zeroXLaw\_support}, \texttt{poisson\_local}\\
Corollary~\ref{cor:zero-four} & \texttt{density\_four\_regular}, \texttt{density\_four\_critical}\\
Corollary~\ref{cor:zero-tail} & \texttt{tail\_probability\_limit}, \texttt{zero\_moment\_iff}\\
Proposition~\ref{prop:dual} & \texttt{dual\_link}, \texttt{band\_elliptic}\\
Corollary~\ref{cor:spectral-density} & \texttt{lawCDF\_density\_integral}, \texttt{lawCDF\_band\_integral\_ae}\\
Theorem~\ref{thm:critical-scaling} & \texttt{criticalLaw\_limit}, \texttt{four\_thirds\_quantile}\\
Equation~\eqref{eq:critical-rank} & \texttt{critical\_rank\_explicit}, \texttt{critical\_rank\_asymptotic}\\
\hline
Theorem~\ref{thm:quartic} & \texttt{critical\_limit}, \texttt{Level.unique}, \texttt{Level.ordered}\\
 & \texttt{Level.classify}, \texttt{Level.laguerre\_polya}\\
Corollary~\ref{cor:interlace} & \texttt{complementary\_same\_rank}, \texttt{complementary\_next\_rank}\\
Section~\ref{sec:sector} & \texttt{radial\_equation}, \texttt{State.gauge\_equation}\\
Corollary~\ref{cor:sector} & \texttt{sector\_equation}, \texttt{sector\_limit}, \texttt{Level.axes}, \texttt{gap\_limit}\\
 & \texttt{Level.sector\_square\_integrable}\\
Corollary~\ref{cor:tracking} & \texttt{critical\_tracking}, \texttt{Tracks.limit}, \texttt{Window.track}\\
\hline
\end{tabular}
\end{center}

\section*{Use of AI}
OpenAI Codex assisted with the mathematical arguments, the Lean
formalization, the numerical checks and the preparation of the
manuscript. A review by ChatGPT suggested extensions including the
quartic limit. The arguments and formal proofs in this version were
developed and checked in the course of revision.

\end{document}